\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
 urlcolor=blue!45!black,pdftitle={On Green's Problem 55: an inverse theorem for a directional Gowers-type norm},
 pdfsubject={An inverse theorem with a single-exponential bound}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}

\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm F}
\newcommand{\mingap}{\operatorname{mingap}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\Ran}{\operatorname{Ran}}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}

\newcommand{\PP}{\mathcal P}

\newcommand{\ii}{\mathrm i}
\newcommand{\ep}{e_p}
\title{\textbf{On Green's Problem 55: a Gowers-type norm on $\F_p^n \times \F_p^n$}}
\author{Nevil Wrigley}
\date{22 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(G=\F_p^n\), where \(p\) is an odd prime. Answering Problem~55 of
B.~Green's list \cite{Green}, we prove an inverse theorem for the cube
average on \(G^2\) obtained by taking one multiplicative difference in
each of the horizontal, vertical, and antidiagonal directions. If a
one-bounded function \(f\) has cube average at least \(\delta\), then
\(f\) correlates, by at least \(p^{-(C/\delta)^C}\), with a product of
three one-variable functions (of \(x\), of \(y\), and of \(x+y\)) and a
bilinear phase. The constant \(C\) is absolute; in particular, the
bound is independent of the dimension \(n\).

In outline, the proof runs as follows. First, a positive kernel on each diagonal
selects a space of dimension \(O(\delta^{-1})\) which retains
correlation with \(f\), and on which translation along the diagonal
acts unitarily. Second, we reduce this matrix-valued structure to
scalar phases by constructing a translation-compatible Hermitian
matrix field whose eigenvalues are well separated on most diagonals.
The quantitative inputs here are a polynomial family of matrix tests
that detects every nonscalar two-dimensional compression, and an
argument with convex sums of eigenvalues showing that small spectral
gaps occur only with polynomially small probability. Third, a Fourier
localization argument and an elementary stability theorem for scalar
two-cocycles express each scalar phase as a short combination of the
required test functions. Throughout, the logarithm of every partition
size remains polynomial in \(\delta^{-1}\); this is what yields a
single-exponential bound. The paper is self-contained: all auxiliary
results, including the construction of coordinates and the
near-equality theorem, are proved here.
\end{abstract}

\tableofcontents
\newpage

\section{Introduction}\label{intro:section}

Let \(p\) be an odd prime and let \(G=\F_p^n\). For a complex-valued
function on an abelian group, write
\[
                 \Delta_v f(z)=f(z)\overline{f(z+v)}.
\]
All averages below use normalized counting measure. For
\(f:G^2\to\C\), define
\begin{equation}\label{intro:beta}
 \beta(f)=\E_{x,y,h,k,t\in G}
       \Delta_{(h,0)}\Delta_{(0,k)}\Delta_{(t,-t)}f(x,y).
\end{equation}
This quantity is real and nonnegative, as will follow from the
rectangle identity \eqref{prelim:rectangle} in
Section~\ref{prelim:section}; when \(|f|\le1\), it lies in \([0,1]\).
As is customary for Gowers-type norms, we also write
\(D(f)=\beta(f)^{1/8}\).

For \(u\in\F_p\), put \(\ep(u)=\exp(2\pi\ii u/p)\).
A \emph{test} in the original coordinates is a function
\[
           a_1(x)a_2(y)a_3(x+y)\ep(B(x,y)),
\]
where the \(a_i:G\to\C\) have modulus at most one and
\(B:G\times G\to\F_p\) is bilinear.
If moreover \(|a_1|=|a_2|=|a_3|=1\), we call the test a
\emph{test phase}. Let \(\tau(f)\) be the supremum of the absolute
correlation \(|\E_{x,y}f(x,y)\overline{T(x,y)}|\) of \(f\) with tests
\(T\). Since the class of tests is closed under conjugation, it is
immaterial whether the conjugate is placed on \(f\) or on the test.

\begin{theorem}\label{thm:main}
There is an absolute constant \(C\ge1\) such that, for every odd
prime \(p\), every \(n\ge0\), every \(0<\delta\le1\), and every
function \(f:G^2\to\C\) with \(|f|\le1\),
\[
              \beta(f)\ge\delta
       \quad\Longrightarrow\quad
              \tau(f)\ge p^{-(C/\delta)^C}.
\]
The one-variable factors in the correlating test may be chosen to
have modulus one, and the bilinear form may be chosen alternating.
\end{theorem}

This answers Problem 55 posed by Ben Green \cite{Green}.

The form of the conclusion reflects the three directions. A phase
depending only on \(x\), only on \(y\), or only on \(x+y\) is
annihilated (that is, sent to the constant function \(1\)) by the
vertical, horizontal, or antidiagonal difference, respectively, and a
bilinear phase is annihilated after all three differences have been
taken. Consequently every test phase has cube average one, so each
type of factor in a test is invisible to the cube average.

The bilinear factor, in particular, cannot in general be absorbed into
the three one-variable factors. To see this, fix a phase \(s\) on
\(G^2\) and a base point \((X,Y)\), and consider the \emph{normalized
rectangle}
\[
 N_s(h,k)=\frac{s(X+h,Y+k)\,s(X,Y)}{s(X+h,Y)\,s(X,Y+k)}.
\]
If \(s(x,y)=a_1(x)a_2(y)a_3(x+y)\) with unimodular factors, then
\[
 N_s(h,k)=\frac{a_3(X+Y+h+k)\,a_3(X+Y)}{a_3(X+Y+h)\,a_3(X+Y+k)},
\]
which is symmetric in \(h\) and \(k\). If instead
\(s(x,y)=\ep(B(x,y))\), then \(N_s(h,k)=\ep(B(h,k))\). On
\(\F_p^2\times\F_p^2\), the alternating form
\(B(x,y)=x_1y_2-x_2y_1\) therefore gives a bilinear phase that is not
a product of phases of \(x\), \(y\), and \(x+y\).

On the other hand, only the alternating part of a bilinear form is
needed. Since \(p\) is odd, every bilinear form is the sum of a
symmetric and an alternating form. If \(S\) is symmetric and
\(Q(x)=S(x,x)/2\), then
\[
                    S(x,y)=Q(x+y)-Q(x)-Q(y),
\]
so the symmetric phase \(\ep(S(x,y))\) can be absorbed into the three
one-variable factors. The assertion about their moduli follows by
optimizing the factors one at a time: once the other factors are
fixed, the correlation is linear in the remaining one-variable
function, and the best one-bounded choice can be taken to be a phase.

\subsection{Context}

Directional uniformity norms arise naturally when Cauchy--Schwarz
is applied to configurations whose increments lie in specified
subspaces. Mili\'cevi\'c formulates an inverse problem in this
generality and discusses the horizontal, vertical, and antidiagonal
directions in connection with squares \cite{Milicevic}. The
corresponding problem over \(\F_5^n\), with the diagonal direction
in place of the antidiagonal direction, appears as Problem~4.5 in
Peluse's survey \cite{Peluse}; reflection in the second coordinate
interchanges the two formulations. Exact solutions and qualitative
stability for related partial difference equations also fit the
cohomological framework developed by Austin \cite{Austin}. The
arguments below are finite and quantitative, and none of these works
is needed as an input to the proof.

\subsection{Outline of the proof}

It is convenient to reflect the second coordinate
(Section~\ref{prelim:section}). The antidiagonal direction then becomes
simultaneous translation \(T_h(a,b)=(a+h,b+h)\), which preserves each
diagonal \(\{a-b=d\}\). The proof has four stages. Since the aim is a
single-exponential bound, we indicate at each stage where the size of
the bound is determined.

\emph{Stage 1: spectral spaces along the diagonals
(Section~\ref{bundle:section}).} On each diagonal, a positive kernel
built from \(f\) selects a space of dimension \(O(\delta^{-1})\).
Translation along the diagonal carries these spaces to one another
unitarily, so that, in suitable coordinates, it acts by a unitary
cocycle \(\sigma_h\), and \(f\) retains a definite correlation with a
fixed linear functional of the resulting vector field. We choose the
coordinates at one prescribed accuracy, with the logarithm of their
rectangular partition complexity bounded by a polynomial
(Appendix~\ref{basis:section}).

\emph{Stage 2: a Hermitian field with separated eigenvalues
(Section~\ref{separation:section}).} We seek a Hermitian matrix field
\(A_*\) with \(A_*(T_hz)=\sigma_h(z)A_*(z)\sigma_h(z)^*\) whose
eigenvalues are separated by a polynomially small gap on most
diagonals. There are three quantitative ingredients. A tensor argument
shows that an explicit class of fields detects a nonscalar
compression on any family of two-dimensional planes of positive
measure (Lemma~\ref{lem:detector}). A bounded covariance potential
selects polynomially many such fields which, together, detect every
plane on most diagonals (Lemma~\ref{lem:selection}). Finally, convex
sums of eigenvalues show that a random linear combination of the
selected fields has a small gap only with polynomially small
probability (Lemma~\ref{lem:gap}).

\emph{Stage 3: scalarization (Section~\ref{eigen:section}).} The
separated eigenvalues allow us to choose eigenvectors with controlled
step approximations. Translation acts on each eigenvector by a scalar
phase, so the correlating function becomes a sum of \(O(\delta^{-1})\)
terms, each a controlled coefficient times a scalar phase.

\emph{Stage 4: scalar phases (Section~\ref{scalar:section}).} A Fourier
argument localizes each scalar phase to a product of cosets, where a
near-extremal cube average yields a test phase by the stability
theorem of Appendix~\ref{near:section}. Transport along the diagonals,
followed by iteration on the remaining diagonals, gives a global
approximation by a combination of tests. Its cost is at most \(p\)
raised to a power polynomial in \(\delta^{-1}\). All partition sizes
in the argument have polynomial logarithms, so they contribute only to
this polynomial power, and the final bound is single-exponential.

Section~\ref{completion:section} chooses all parameters and closes the
argument. The order matters: every accuracy required of the initial
coordinates is determined from \(\delta\) alone, before those
coordinates are constructed. The appendices prove the three auxiliary
ingredients used in the body: near-equality stability
(Appendix~\ref{near:section}), controlled coordinates for the spectral
spaces (Appendix~\ref{basis:section}), and a matrix factorization
inequality (Appendix~\ref{matrix:section}).

\subsection{Notation and conventions}

Throughout, \(p\) is an odd prime, \(G=\F_p^n\), and
\(\ep(u)=\exp(2\pi\ii u/p)\) for \(u\in\F_p\). We write \(\T\) for the
unit circle; a \emph{phase} is a function with values in \(\T\), and a
function is \emph{one-bounded} if its values have modulus at most one.
All averages \(\E\) use normalized counting measure, and \(L^2\) norms
of functions on finite sets are normalized accordingly; a subscript
such as \(\norm{\cdot}_{2,R}\) or \(\E_R\) indicates normalized measure
on the set \(R\). Inner products are linear in the second argument.

Vector norms are Euclidean, and finite matrices carry the unnormalized
Frobenius norm \(\norm{M}_{\HS}=(\Tr M^*M)^{1/2}\), the operator norm
\(\norm{M}_{\op}\), or the trace norm \(\norm{M}_1\), unless explicitly
stated otherwise. For a matrix field \(X_h(z)\) depending on
\(h\in G\) and \(z\in G^2\), we write
\(\norm{X}_{L^2_{h,z}(\HS)}=(\E_{h,z}\norm{X_h(z)}_{\HS}^2)^{1/2}\),
and similarly for other norms and variables.

The letter \(C\) denotes a positive absolute constant which may change
from one occurrence to the next. A quantity is \emph{polynomial} in
specified parameters \(x_i\ge0\) if it is at most
\((C+\sum_i x_i)^C\). We use this convention only for a fixed number of
compositions; in particular, it never hides an exponent depending on a
partition size or on \(\delta\).

\subsection{AI declaration}

This paper was generated during several sessions with ChatGPT. The author sent it to Ben Green, who said that since September he had been writing a human-readable paper on a similar result, also obtained using AI, with James Leng and Sarah Peluse. They additionally use the result to obtain bounds for subsets of $\F_p^n \times \F_p^n$ not containing any square $(x, y), (x , y + d), (x + d, y), (x + d, y + d)$. 

Ben Green said he was happy for my paper to be posted on Hexagon.

\section{Rectangles, translation, and step approximation}\label{prelim:section}

\subsection{Reflected coordinates and the rectangle identity}

For the proof we make the change of variables \(a=x\), \(b=-y\),
and retain the letter \(f\) for the reflected function. Put
\[
           z=(a,b),\qquad d=a-b,\qquad T_hz=(a+h,b+h).
\]
The third direction is now simultaneous translation. A test becomes
\begin{equation}\label{prelim:test}
                    u(a)v(b)w(a-b)\ep(B(a,b)).
\end{equation}
Under this change of coordinates the antidiagonal increment
\((t,-t)\) becomes \((t,t)\), the vertical increment changes sign
(which is immaterial, since it is uniformly distributed), and \(x+y\)
becomes \(a-b\). Thus both \(\beta\) and \(\tau\) are preserved, with
the bilinear form changed accordingly.
For a rectangle \(w=(a_0,a_1,b_0,b_1)\), write
\[
 \square g(w)=g(a_0,b_0)\overline{g(a_0,b_1)}
                    \overline{g(a_1,b_0)}g(a_1,b_1),
 \qquad
 \norm g_\square^4=\E_w\square g(w).
\]
The latter expression is nonnegative: it is
\(\E_{b_0,b_1}|\E_a g(a,b_0)\overline{g(a,b_1)}|^2\).
The definition makes sense equally on a product of two finite
probability spaces, and in particular on a product of cosets.

For a subgroup \(H\le G\) and a function \(F\) of several variables
\(x_1,\ldots,x_k\), put
\[
 \mathcal I_HF(x_1,\ldots,x_k)=\E_{h\in H}F(x_1+h,\ldots,x_k+h).
\]
Applied to a function of a rectangle \(w=(a_0,a_1,b_0,b_1)\), this
translates all four coordinates, that is, it applies \(T_h\) to all
four vertices \((a_i,b_j)\). The operator \(\mathcal I_H\) is an
orthogonal projection in \(L^2\): it is self-adjoint, and applying it
twice has the same effect as applying it once. Directly from the
definitions,
\begin{equation}\label{prelim:rectangle}
 \begin{split}
 D(g)^8:=\beta(g)
   &=\E_h\norm{g\,\overline{T_hg}}_\square^4\\
   &=\E_w\square g(w)\,
                \overline{\mathcal I_G\square g(w)}
     =\norm{\mathcal I_G\square g}_2^2.
 \end{split}
\end{equation}
Here \((T_hg)(z)=g(T_hz)\). For the first equality, recall that in
the reflected coordinates the third difference is
\(\Delta_{(h,h)}\), so \(\beta(g)\) is the average over \(h\) of the
cube average of \(g\,\overline{T_hg}\) in the horizontal and vertical
directions; writing \(a_0=a\), \(a_1=a+h'\), \(b_0=b\), \(b_1=b+k\) for
the base point and the remaining increments \(h',k\), that cube
average is \(\norm{g\,\overline{T_hg}}_\square^4\). For the second,
note that
\(\square(g\,\overline{T_hg})(w)=\square g(w)\,\overline{\square g(T_hw)}\),
where \(T_h\) acts on all four vertices, and average over \(h\). The
last equality is the orthogonal projection identity
\(\ip{\mathcal I_GF}{F}=\norm{\mathcal I_GF}_2^2\). These formulas
also hold on a product of cosets of \(H\), with all increments
restricted to \(H\).

\begin{lemma}[Rectangular Cauchy--Schwarz]\label{prelim:box-cs}
For functions \(g_{ij}\) on \(A_i\times B_j\), where the four
sets have uniform probability measure,
\[
 \left|\E\prod_{i,j=0}^1\mathcal C^{i+j}g_{ij}(a_i,b_j)\right|
       \le\prod_{i,j=0}^1\norm{g_{ij}}_{\square(A_i,B_j)}.
\]
Here \(\mathcal C\) is complex conjugation.
Also, if \(|u|,|v|\le1\), then
\[
                     |\E_{a,b}g(a,b)u(a)v(b)|\le\norm g_\square.
\]
\end{lemma}

\begin{proof}
Average the first expression in each \(b\)-coordinate, and apply
Cauchy--Schwarz in \((a_0,a_1)\). Its square is at most the product,
over \(j=0,1\), of
\[
 R_j=\E_{a_0,a_1}
       \left|\E_{b\in B_j}g_{0j}(a_0,b)
                                    \overline{g_{1j}(a_1,b)}\right|^2.
\]
Expanding the square and applying Cauchy--Schwarz in the two
\(b\)-variables gives
\[
 R_j\le\norm{g_{0j}}_\square^2\norm{g_{1j}}_\square^2.
\]
This proves the first assertion. For the second, first apply
Cauchy--Schwarz in \(a\), expand, and then apply it in
\((b,b')\). The resulting fourth-power bound is
\[
 |\E g u v|^4\le
       \E_{b,b'}\left|\E_a g(a,b)\overline{g(a,b')}\right|^2
       =\norm g_\square^4.
\]
\end{proof}

\subsection{Finite averages and rectangular partitions}

A function on \(G^2\) is \emph{\(L\)-step} if it is constant on
the products of two partitions of \(G\), each with at most \(L\)
classes. For a vector- or matrix-valued function, the same pair of
partitions must determine all coordinates. Refining finitely many
partitions multiplies their class counts; equivalently, it adds
their logarithms. All vector norms are Euclidean and all finite
matrix Frobenius norms are unnormalized, except where explicitly
stated otherwise. Inner products are linear in the second argument.

\begin{lemma}[Sampling a Hilbert-space average]\label{prelim:sampling}
Let \(X\) be a random vector in a Hilbert space, with
\(\E\norm X^2\le1\). For every positive integer \(q\), some
sample \(X_1,\ldots,X_q\) satisfies
\[
                   \left\|q^{-1}\sum_{i=1}^qX_i-\E X\right\|^2
                                      \le q^{-1}.
\]
The same assertion holds for Hilbert-valued functions, using their
\(L^2\) space as the Hilbert space.
\end{lemma}

\begin{proof}
Take independent samples. Expanding the squared norm, the mixed
terms have mean zero after subtracting \(\E X\). Thus
\[
 \E\left\|q^{-1}\sum_i(X_i-\E X)\right\|^2
       =q^{-1}\E\norm{X-\E X}^2\le q^{-1}.
\]
At least one sample attains the average bound.
\end{proof}

\begin{lemma}[Approximating product averages]
\label{prelim:rankone-step}
Suppose that
\[
                h(a,b)=\E_\omega u_\omega(a)v_\omega(b),
                \qquad |u_\omega|,|v_\omega|\le1.
\]
For every \(0<e\le1/2\), there
is a one-bounded \(L\)-step function \(h_e\) such that
\[
          \norm{h-h_e}_2\le e,
          \qquad \log L\le Ce^{-2}\log(C/e).
\]
\end{lemma}

\begin{proof}
Use Lemma~\ref{prelim:sampling} with
\(q=\lceil4e^{-2}\rceil\) to approximate the average by \(q\)
products, with error at most \(e/2\). Round each one-variable
factor to a point of an \(e/8\)-net in the closed unit disk.
Such a net has at most \((C/e)^2\) points, by a square grid followed
by nearest-point projection to the disk. Changing the two factors
costs at most \(e/4\) in each product. Refine the \(q\) rounding
partitions in each variable. Their class count is at most
\((C/e)^{2q}\), and the average of the rounded products remains
one-bounded. These observations give the assertion.
\end{proof}

We will repeatedly use two further elementary facts.
\begin{enumerate}[label=(\roman*)]
\item Conditional expectation onto a partition does not increase the
\(L^2\) distance to any function measurable with respect to that
partition, and it maps functions with values in a closed convex set
(such as the unit disk, or the unit ball of a matrix norm) to
functions with values in the same set.
\item (Telescoping.) If \(x_1,\ldots,x_k\) and \(y_1,\ldots,y_k\) have
operator norm at most one, then
\[
 \norm{x_1\cdots x_k-y_1\cdots y_k}\le\sum_{i=1}^k\norm{x_i-y_i},
\]
and similarly for tensor products. We use this for the unitary and
contraction factors below, with the differences measured in
Euclidean or Frobenius norm.
\end{enumerate}

\section{Spectral spaces along the diagonals}\label{bundle:section}

The simultaneous translations \(T_h(a,b)=(a+h,b+h)\) preserve each
diagonal \(a-b=d\). We first collect the values of \(f\) on a diagonal
into one vector. A positive operator will select a bounded-dimensional
part of that vector which retains correlation with \(f\).
The operator is covariant under translation, so its selected spaces
are transported unitarily along each diagonal.

We use the inner product
\(\ip{g}{h}=\E_i\overline{g(i)}h(i)\) on \(L^2(G)\), linear in the
second argument. An array \(A(i,j)\) denotes an integral kernel:
\[
                 (Ag)(i)=\E_j A(i,j)g(j).
\]
Thus its ordinary operator trace is \(\E_iA(i,i)\), rather than
\(\sum_iA(i,i)\). Coordinate vectors and finite coordinate matrices
have their usual, unnormalized Euclidean and Frobenius norms.

\begin{lemma}[Coordinates on the diagonals]\label{bundle:coordinates}
Suppose \(|f|\le1\), \(\beta(f)\ge\delta>0\), and
\(r=\lceil8/\delta\rceil\). Fix a desired accuracy \(0<\zeta\le1/2\).
There exist \(\delta/8\le\lambda\le\delta/4\), a column
\(u(z)\in\C^r\), a row \(\ell(z)\in\C^{1\times r}\), and unitary
matrices \(\sigma_h(z)\) such that
\begin{equation}\label{bundle:correlation}
 \norm{u(z)}\le1,\qquad \norm{\ell(z)}\le\lambda^{-1/2}\le\lambda^{-1},\qquad
 \re\E_z\overline{f(z)}\,\ell(z)u(z)\ge3\delta/4.
\end{equation}
They satisfy the exact identities
\begin{equation}\label{bundle:cocycle}
 u(T_hz)=\sigma_h(z)u(z),\qquad
 \sigma_{h+k}(z)=\sigma_h(T_kz)\sigma_k(z).
\end{equation}
There is an orthogonal projection \(P_{\rm act}(d)\) onto the first
\(m(d)\le r\) coordinates, with \(d=a-b\), for which
\[
 u=P_{\rm act}u,\qquad \ell=\ell P_{\rm act}.
\]
The matrices \(\sigma_h\) preserve this active space and are the
identity on its orthogonal complement.

The row and cocycle have step approximants \(\widetilde\ell\) and
\(\widetilde\sigma_h\), with \(\norm{\widetilde\ell}\le\lambda^{-1}\)
and \(\widetilde\sigma_h\) unitary, such that
\begin{equation}\label{bundle:step-errors}
 \norm{\ell-\widetilde\ell}_{L^2_z}\le\zeta,\qquad
 \norm{\sigma-\widetilde\sigma}_{L^2_{h,z}(\HS)}\le\zeta,
 \qquad
 \log L\le(C+\delta^{-1}+\zeta^{-1})^C.
\end{equation}
Here \(L\) bounds the number of classes in each vertex partition.
The partitions for the cocycle may depend on \(h\).
\end{lemma}

In words: \(u(z)\) records, in an orthonormal basis of the selected
space on the diagonal through \(z\), the coordinates of the part of
the vector of values of \(f\) along that diagonal lying in the
selected space; \(\ell(z)\) is evaluation at the base point in these
coordinates; and \(\sigma_h(z)\) is the change of coordinates under
translation by \(h\).

The parameter \(\zeta\) is fixed before the coordinates are chosen.
No assertion is made that the same coordinates work with the displayed
bound at every finer accuracy. This single prescribed accuracy is
enough for the proof; the later parameters will be chosen so that
all uses of these approximations request errors at least \(\zeta\).

\begin{proof}
For \(t\in G\), write
\[
 \rho_t(a,b)=f(a,b)\overline{f(a+t,b+t)},\qquad
 w_t(a,b)=\E_{c,s}\rho_t(c,b)\rho_t(a,s)\overline{\rho_t(c,s)}.
\]
The function \(w_t\) is an average of products of one-bounded
functions of \(a\) and of \(b\). Moreover,
\[
 \E_{a,b}\overline{\rho_t(a,b)}\,w_t(a,b)
                      =\norm{\rho_t}_{\square}^4.
\]
This is the conjugate of the rectangular average, which is real.

Set \(v_z(i)=f(T_i z)\), and define
\begin{equation}\label{bundle:kernel}
       A_z(i,j)=w_{j-i}(T_i z).
\end{equation}
To see its positivity, introduce vectors in \(L^2(G^2)\):
\begin{equation}\label{bundle:gram-vectors}
 \xi_{z,i}(c,s)=
 \overline{f(c+i,b+i)}\,
 \overline{f(a+i,s+i)}\,f(c+i,s+i).
\end{equation}
Changing \(c,s\) by \(i\) in the inner product gives
\[
       A_z(i,j)=\ip{\xi_{z,i}}{\xi_{z,j}}.
\]
Thus \(A_z\) is positive and
\(\Tr A_z=\E_i\norm{\xi_{z,i}}_2^2\le1\). Its spectrum is contained
in \([0,1]\).
Writing \(t=j-i\), and then replacing \(z\) by \(T_i z\), gives
\begin{equation}\label{bundle:energy}
 \E_z\ip{v_z}{A_zv_z}
   =\E_{t,z}\overline{\rho_t(z)}w_t(z)
   =\beta(f)\ge\delta.
\end{equation}

For the moment take any \(\lambda\in[\delta/8,\delta/4]\).
Let \(P_z\) be the spectral projection of \(A_z\) onto the eigenvalues
strictly greater than \(\lambda\), and put
\(H_z=\Ran P_z\), \(m_z=\dim H_z\). The trace bound implies
\(m_z\le\lambda^{-1}\le r\). Since \(A_z\le\lambda I+P_z\),
\begin{equation}\label{bundle:projection-energy}
                   \E_z\norm{P_zv_z}_2^2\ge\delta-\lambda\ge3\delta/4.
\end{equation}

The evaluation vectors \(c_j(z)=P_z(\,\cdot\,,j)\) obey
\begin{equation}\label{bundle:columns}
 \ip{c_i(z)}{c_j(z)}=P_z(i,j),\qquad
 \E_j c_j(z)c_j(z)^*=I_{H_z}.
\end{equation}
Indeed \(\ip{c_j}{g}=g(j)\) for \(g\in H_z\). Also
\(P_z\le\lambda^{-1}A_z\), so
\begin{equation}\label{bundle:evaluation-bound}
       \norm{c_j(z)}_2^2=P_z(j,j)
                 \le\lambda^{-1}A_z(j,j)\le\lambda^{-1}.
\end{equation}
In particular evaluation at any point has norm at most
\(\lambda^{-1/2}\), hence at most \(\lambda^{-1}\).

Let \(S_hg(i)=g(i+h)\). Formula \eqref{bundle:kernel} gives
\[
                  A_{T_hz}=S_hA_zS_h^*,
\]
and therefore \(P_{T_hz}=S_hP_zS_h^*\).
The shift \(S_h\) maps \(H_z\) unitarily onto \(H_{T_hz}\), and \(m_z\)
depends only on \(d=a-b\).
Choose an orthonormal basis of \(H_z\), and let \(\mathcal U_z:\C^r\to L^2(G)\)
send the first \(m_z\) standard basis vectors to it and the other
vectors to zero. Then
\[
 \mathcal U_z\mathcal U_z^*=P_z,\qquad \mathcal U_z^*\mathcal U_z=P_{\rm act}(d).
\]
Define
\[
 u(z)=\mathcal U_z^*v_z,\qquad
 \ell(z)=\bigl((\mathcal U_ze_j)(0)\bigr)_{j=1}^r,
\]
and
\begin{equation}\label{bundle:sigma}
       \sigma_h(z)=\mathcal U_{T_hz}^*S_h\mathcal U_z+I-P_{\rm act}(d).
\end{equation}
This is unitary: its first summand is the unitary change of coordinates
on the active space, and its second summand is the identity on the
complement. Composition of shifts proves the cocycle identity.
The equality \(v_{T_hz}=S_hv_z\) proves the other identity in
\eqref{bundle:cocycle}.

The norm bounds follow from orthogonal projection and
\eqref{bundle:evaluation-bound}. Finally,
\(\ell(z)u(z)=(P_zv_z)(0)\). Translation covariance and averaging
over a new uniform shift \(i\) show
\[
 \E_z\overline{f(z)}\,\ell(z)u(z)
 =\E_z\E_i\overline{v_z(i)}(P_zv_z)(i)
 =\E_z\norm{P_zv_z}_2^2.
\]
This proves \eqref{bundle:correlation} for any choice of bases.

It remains to make that choice with controlled rectangular complexity.
Lemma~\ref{basis:coordinates} below chooses \(\lambda\) in the specified
interval and bases for which \eqref{bundle:step-errors} holds.
None of the exact identities or estimates just proved depends on
that choice.
\end{proof}

Fix these coordinates from now on. Comparing them to the coordinates
at the point \((d,0)\) on each diagonal gives
\begin{equation}\label{bundle:Phi}
 \Phi(a,b)=\sigma_b(d,0),\qquad u_0(d)=u(d,0).
\end{equation}
The cocycle law yields
\begin{equation}\label{bundle:Phi-laws}
 \Phi(T_hz)=\sigma_h(z)\Phi(z),\qquad
                     u(z)=\Phi(z)u_0(d).
\end{equation}
Both \(\Phi\) and \(\sigma_h\) preserve the active space and fix its
orthogonal complement.

The spectral construction gives more than a correlation with \(f\).
Every equivariant vector in the active space has a nontrivial
directional cube average.

\begin{lemma}[Nondegeneracy of the active space]\label{bundle:nondegeneracy}
Let \(F(z)\in\Ran P_{\rm act}(d)\), with \(\norm{F(z)}\le1\), satisfy
\(F(T_hz)=\sigma_h(z)F(z)\). Then \(g(z)=\lambda\ell(z)F(z)\) is
one-bounded and
\begin{equation}\label{bundle:lower-bound}
                 D(g)^2\ge\lambda^3\norm{F}_{L^2_z}^2.
\end{equation}
\end{lemma}

\begin{proof}
On the diagonal through \(z\), its vector of values is
\[
 v_z^g(h)=g(T_hz)
       =\lambda\bigl(\mathcal U_{T_hz}\sigma_h(z)F(z)\bigr)(0)
       =\lambda\bigl(\mathcal U_zF(z)\bigr)(h).
\]
Thus \(v_z^g\in H_z\) and
\(\norm{v_z^g}_2=\lambda\norm{F(z)}\).
Since \(A_z\ge\lambda I\) on \(H_z\), the same expansion as in
\eqref{bundle:energy} gives
\[
 \lambda^3\norm{F}_2^2
 \le \E_z\ip{v_z^g}{A_zv_z^g}
 =\E_{h,z}w_h(z)\overline{g(z)}g(T_hz)
 \le\E_h\norm{g\,\overline{T_hg}}_{\square}.
\]
For the last inequality, use that \(w_h\) is an average of bounded
products of a function of \(a\) and a function of \(b\), and apply
rectangular Cauchy--Schwarz.
Taking the fourth-power mean in \(h\) and using
\eqref{prelim:rectangle} bounds the last expression by \(D(g)^2\).
\end{proof}

\section{Separating equivariant matrix fields}\label{separation:section}

Fix the coordinates supplied by Lemma~\ref{bundle:coordinates}, at
an accuracy \(\zeta\) which will be chosen in
Section~\ref{completion:section}. Write \(P(d)=P_{\rm act}(d)\).
We use the normalized row \(\lambda\ell\), which has norm at most
one and a contraction step approximation of error at most \(\zeta\).
The cocycle has a unitary step approximation with joint \(L^2\)
error at most \(\zeta\). Let \(L\ge2\) be a common class bound, so
\begin{equation}\label{eq:initial-complexity}
                      \log L\le(C+\delta^{-1}+\zeta^{-1})^C.
\end{equation}
The unitary field \(\Phi\) from \eqref{bundle:Phi} satisfies
\begin{equation}\label{eq:Phi}
 \Phi(T_hz)=\sigma_h(z)\Phi(z),\qquad u(z)=\Phi(z)u_0(d).
\end{equation}
We will repeatedly use the following consequence of
Lemma~\ref{bundle:nondegeneracy}: for any active column of norm at
most one satisfying \(F(T_hz)=\sigma_h(z)F(z)\),
\begin{equation}\label{eq:bundle-lower}
                   D(\lambda\ell F)^2\ge\lambda^3\norm F_2^2.
\end{equation}
The purpose of this section is to construct a Hermitian field
compatible with the same cocycle and with a polynomial lower bound
for its spectral gaps on most diagonals.

The natural source of compatible fields is averaging along the
diagonals: for any matrix field \(X\), the field \(\Pi X\) defined in
Section~\ref{separation:detector} is automatically compatible with the
cocycle, and on the diagonal \(d\) its eigenvalues are those of a
single matrix \(V_X(d)\). The difficulty is to choose \(X\) so that
\(V_X(d)\) has well separated eigenvalues. A repeated eigenvalue means
that the compression of \(V_X(d)\) to some two-dimensional plane is
scalar, so we need fields which, between them, see every plane. We
first build an invariant tensor from \(f\)
(Section~\ref{separation:tensor}), and use it to show that an explicit
class of fields detects a nonscalar compression on any family of
planes of positive measure (Lemma~\ref{lem:detector}). We then select
polynomially many fields that work for every plane on most diagonals
(Lemma~\ref{lem:selection}), and show that a random combination of
them has polynomially separated eigenvalues (Lemma~\ref{lem:gap} and
Corollary~\ref{cor:field-gap}). Finally we record the complexity of the
resulting field.

\subsection{An invariant four-index tensor}\label{separation:tensor}

For a rectangle \(w=(a_0,a_1,b_0,b_1)\), write
\(z_{ij}=(a_i,b_j)\), \(d_{ij}=a_i-b_j\). The corners \(01,10\)
are conjugated in a rectangular product. Accordingly, let
\[
 G_w=\Phi(z_{00})\otimes\overline{\Phi(z_{01})}
               \otimes\overline{\Phi(z_{10})}\otimes\Phi(z_{11}),
\]
and let \(C_w\) be the analogous tensor product of the four rows
\(\lambda\ell(z_{ij})\), with the same conjugations.
Let \(I_4\) record the orbit under simultaneous translation of the four
vertices. Define
\begin{equation}\label{eq:fixed-tensor}
 \psi(w)=\E\bigl((C_wG_w)^*\mid I_4\bigr),\qquad F(w)=G_w\psi(w).
\end{equation}
These are columns in \((\C^r)^{\otimes4}\), of norm at most one.
The tensor \(\psi\) is invariant under simultaneous translation.
Both \(\psi\) and \(F\) are independent of any plane field that will be
chosen later.

The covariance law gives the useful formula
\begin{equation}\label{eq:F-average}
 F(w)=\E_h
 \bigl(\sigma_h(z_{00})\otimes\overline{\sigma_h(z_{01})}
       \otimes\overline{\sigma_h(z_{10})}\otimes\sigma_h(z_{11})\bigr)^*
 C_{T_hw}^* .
\end{equation}
In particular, if \(\varepsilon>0\) and
\(\zeta\le\varepsilon/32\), there is a partition
\(\PP\) of \(G\), with at most \(K\) classes, for which
\begin{equation}\label{eq:F0}
 F_0=\E(F\mid\PP(a_0),\PP(a_1),\PP(b_0),\PP(b_1)),
 \quad \norm{F-F_0}_2\le\varepsilon,\quad \norm{F_0}\le1,
\end{equation}
and
\begin{equation}\label{eq:K-bound}
                         \log K\le C\varepsilon^{-2}\log(2L).
\end{equation}
To prove this, replace the eight row and unitary factors in
\eqref{eq:F-average} by their prescribed step approximants.
Telescoping and averaging in \(h\) cost at most \(8\zeta\le
\varepsilon/4\) in \(L^2\). Lemma~\ref{prelim:sampling}, applied
in the Hilbert space of tensor-valued functions of the rectangle,
supplies a sample of \(O(\varepsilon^{-2})\) shifts with error at
most \(\varepsilon/4\). Refine all vertex partitions of the sampled
factors, including their translates, into one partition \(\PP\)
of \(G\). The logarithm of its size is
\(O(\varepsilon^{-2}\log(2L))\). Conditional expectation of \(F\)
onto these four labels improves the approximation and preserves
its unit ball. This proves \eqref{eq:F0}--\eqref{eq:K-bound}.

\subsection{Detecting a nonscalar compression}\label{separation:detector}

For any complex matrix field \(X\), put
\[
 (\Pi X)(z)=\E_h\sigma_h(z)^*X(T_hz)\sigma_h(z),\qquad
 V_X(d)=\Phi(z)^*(\Pi X)(z)\Phi(z).
\]
Equivalently, \(V_X(d)\) is the average of
\(\Phi(a,b)^*X(a,b)\Phi(a,b)\) over \(a-b=d\).
This follows by substituting \eqref{eq:Phi} into the average.
In particular \(V_X\) depends only on \(d\), and
\[
       (\Pi X)(T_hz)=\sigma_h(z)(\Pi X)(z)\sigma_h(z)^*.
\]
For a rank-two orthogonal projection \(R\), define
\[
                 D_R M=RMR-\tfrac12\Tr(RMR)R.
\]
This is the orthogonal projection onto the complex matrices supported
on \(R\) and traceless there. On Hermitian matrices it is an orthogonal
projection in the real Frobenius Hilbert space.

Fix \(K\ge2\); in the application, \(K\) is the class bound from
\eqref{eq:K-bound}. Let \(\mathcal X_K\) contain the Hermitian real and
imaginary parts of all fields
\begin{equation}\label{eq:large-class}
             H(a,b)=h(a,b)v(a)w(b)E_{kl},
\end{equation}
where \(h\) is one-bounded and \(K^3\)-step, \(|v|,|w|\le1\), and
\(E_{kl}\) is a matrix unit. Here the Hermitian real and imaginary
parts mean \((H+H^*)/2\) and \((H-H^*)/(2\ii)\).
Each \(X\in\mathcal X_K\) has
\(\norm{X(z)}_{\HS}\le1\). The constants \(E_{ll}\) are included.
Every fixed member admits Hermitian contraction step approximants at
all precisions \(e\), with
\begin{equation}\label{eq:large-class-complexity}
                         L_X(e)\le K^3(C/e)^4.
\end{equation}
Indeed, retain the table \(h\) and round the two one-variable factors
in the unit disk. The displayed count is deliberately generous.
The definition of the class involves no plane field.

\begin{lemma}[Polynomial detection]\label{lem:detector}
Fix \(0<q_0<1\), choose
\(0<\kappa\le(\lambda^3q_0/(2r))^4\), and put
\[
 \varepsilon=\frac{\kappa^2}{2^{20}(r+1)^3},\qquad
 \nu=\frac{\kappa^2}{2^{20}(r+1)^{15}}.
\]
Suppose \(\zeta\le\varepsilon/32\). Construct \(\PP,K,F_0\)
from \eqref{eq:F0} at this \(\varepsilon\),
before choosing \(Q,R\). If \(Q\subseteq G\), \(\Prob(Q)\ge q_0\),
and \(R(d)\) is a rank-two projection for every \(d\in Q\), then
some \(X\in\mathcal X_K\) satisfies
\begin{equation}\label{eq:detector-conclusion}
                  \E_d\one_Q(d)\norm{D_{R(d)}V_X(d)}_{\HS}>\nu.
\end{equation}
\end{lemma}

\begin{proof}
Suppose every test has the left side of \eqref{eq:detector-conclusion}
at most \(\nu\). Write \(q=\Prob(Q)\), and extend \(R\) arbitrarily off
\(Q\).

\par\medskip\noindent\textbf{Active mass and a nonzero tensor.}\quad
If coordinate \(l\) is inactive on a particular diagonal, then
\(\Phi e_l=e_l\) there and \(V_{E_{ll}}=E_{ll}\). For any plane
\(R\), the rank-one matrix \(RE_{ll}R\) has trace
\(\norm{Re_l}^2\), and its traceless part has Frobenius norm
\(\norm{Re_l}^2/\sqrt2\). Since the constants \(E_{ll}\) belong
to the test class, summing their bounds over the coordinates gives
\[
 r\nu\ge\sum_{l=1}^r\E\one_Q\one_{\{l>m(d)\}}
                   \norm{D_RV_{E_{ll}}}_{\HS}
       =\frac1{\sqrt2}\E\one_Q\Tr(R(I-P)).
\]
Since \(\nu<3q/(2\sqrt2r)\), it follows that
\[
                    \E\one_Q\Tr(RP)\ge q/2.
\]
Choose a standard coordinate vector \(v\) such that
\(\E\one_Q\norm{PRv}^2\ge q/(2r)\), and set
\[
             g(z)=\one_Q(d)\lambda\ell(z)\Phi(z)R(d)v.
\]
The corresponding active column is
\(\one_Q\Phi PRv\). Equation \eqref{eq:bundle-lower} therefore gives
\[
                    D(g)^8\ge
                 \left(\frac{\lambda^3q}{2r}\right)^4\ge\kappa.
\]
The rectangular product of \(g\) is \(C_wG_w\,u(w)\), where \(u\)
is the tensor product of the four columns \(\one_Q(d_{ij})R(d_{ij})v\),
with the usual conjugations. It is orbit-invariant and has norm at
most one. It vanishes unless \(d_{00}\in Q\), and its first index lies
in \(R(d_{00})\). Let \(R_0\) act on that index, set
\(\xi=R_0\psi\), and write \(Q_0=\{w:d_{00}\in Q\}\). The rectangle
identity \eqref{prelim:rectangle} yields
\begin{equation}\label{eq:xi-mass}
                  \kappa\le\E\bigl|\psi^*u\bigr|^2
                          \le\E\one_{Q_0}\norm{\xi}^2.
\end{equation}

\par\medskip\noindent\textbf{A direct reduced-tensor pairing.}\quad
For \(i=01\) or \(10\), arrange a four-index tensor \(v\) as an
\(r^3\)-by-\(r\) matrix \(Z_i(v)\), with index \(i\) as the column
index, and put
\[
 \Gamma_i(v)=Z_i(v)Z_i(v)^*,\qquad
 \gamma_i=\Gamma_i(\psi),\qquad M_i=\Gamma_i(F_0).
\]
If \(U_w\) is the tensor action of the three retained corner matrices,
then
\[
                     \Gamma_i(F)=U_w\gamma_iU_w^*.
\]
Let \(P_R\) apply \(D_{R(d_{00})}\) to every \(00\)-block of a
three-index matrix. Orthogonality of this projection gives the exact
identity
\[
 \norm{P_R\gamma_i}_{\HS}^2
   =\ip{\Gamma_i(F)}{U_w(P_R\gamma_i)U_w^*}.
\]
The elementary estimates
\[
 \norm{\Gamma_i(v)}_{\HS}\le\norm v^2,\qquad
 \norm{\Gamma_i(v)-\Gamma_i(w)}_{\HS}
       \le(\norm v+\norm w)\norm{v-w}
\]
follow by expanding \(ZZ^*-Z'Z'^*=(Z-Z')Z^*+Z'(Z-Z')^*\).
Thus \(\Gamma_i\) is \(2\)-Lipschitz on the unit ball. Also
\(\norm{P_R\gamma_i}_{\HS}\le1\). Hence
\begin{equation}\label{eq:direct-pairing}
 \E\one_{Q_0}\norm{P_R\gamma_i}_{\HS}^2
 \le2\varepsilon+
 \left|\E\one_{Q_0}\ip{M_i}{U_w(P_R\gamma_i)U_w^*}\right|.
\end{equation}
The pairing retains the whole partition table in \(M_i\).
Its bound will depend on the number of matrix indices, but not on
the number of entries in that table.

\par\medskip\noindent\textbf{Expanding matrix indices, without expanding labels.}\quad
For \(i=01\), parameterize the rectangle by
\[
                    (a_0,a_1,b_0,b_1)=(x,y+s,y,y+t).
\]
For fixed \(s,t\), the other two retained corner matrices depend only
on \(y\). Write their prescribed conjugates as \(A(y),C(y)\), so
\(U_w=\Phi(x,y)\otimes A(y)\otimes C(y)\).
Let \(\rho,\sigma,\alpha,\beta\in[r]^2\), and let
\[
 B_{\alpha\beta}(d)
   =D_{R(d)}
      \bigl((\gamma_i)_{(a,\alpha),(c,\beta)}\bigr)_{a,c}.
\]
Because \(\gamma_i\) is orbit-invariant, this block depends only on
\(d=x-y\), once \(s,t\) are fixed. Moreover
\[
                 D_RB_{\alpha\beta}=B_{\alpha\beta},
                 \qquad\norm{B_{\alpha\beta}}_{\HS}\le1.
\]
The pairing in \eqref{eq:direct-pairing} is the sum of at most
\(r^{10}\le r^{12}\) terms, indexed by \(u,v,\rho,\sigma,\alpha,\beta\),
whose integrands are
\begin{align}
 &\overline{(M_i)_{(u,\rho),(v,\sigma)}}
 A_{\rho_1,\alpha_1}C_{\rho_2,\alpha_2}
 \overline{A_{\sigma_1,\beta_1}}\,
 \overline{C_{\sigma_2,\beta_2}}\notag\\[-2pt]
 &\hspace{18mm}\times
 \Tr\!\left(B_{\alpha\beta}(d)
                 \Phi(x,y)^*E_{vu}\Phi(x,y)\right).
 \label{eq:exact-indices}
\end{align}
The first factor is a bounded table of
\(\PP(x),\PP(y),\PP(y+s),\PP(y+t)\). As a function of \(x,y\),
it has at most \(K\) classes in \(x\) and \(K^3\) in \(y\).
The four other scalar entries combine into one bounded function of
\(y\). Thus their product with \(E_{vu}\) is precisely a field \(H\)
of the form \eqref{eq:large-class}.

Average first over \(x-y=d\) in each term. Since
\(B=RBR\) and \(\Tr B=0\), even for a non-Hermitian block,
\[
 \Tr(BV_H)=\Tr(BD_RV_H).
\]
The Hermitian real and imaginary parts of \(H\) belong to
\(\mathcal X_K\). The contradictory assumption and Frobenius
Cauchy--Schwarz therefore bound the integral of each term by \(2\nu\).
For \(i=10\), use
\((a_0,a_1,b_0,b_1)=(x,x+s,y,x+t)\); the extra factors depend only on
\(x\), and the same conclusion holds. We have proved
\begin{equation}\label{eq:reduced-small}
             \E\one_{Q_0}\norm{P_R\gamma_i}_{\HS}^2
                    \le2\varepsilon+2r^{12}\nu.
\end{equation}
All test fields used in this calculation are independent of \(Q,R\);
only the paired blocks \(B_{\alpha\beta}\) carry that dependence.

\par\medskip\noindent\textbf{The two incompatible plane actions.}\quad
Our parameter choices imply
\begin{equation}\label{eq:reduced-L1}
 \E\one_{Q_0}\norm{P_R\gamma_i}_{\HS}
       \le\frac{\kappa}{2^9(r+1)^{3/2}}.
\end{equation}
Put \(\rho_i=\Gamma_i(\xi)\). Its \(00\)-blocks are the compressions
\(RMR\) of those of \(\gamma_i\). The nonscalar parts of these blocks
are precisely \(P_R\gamma_i\). Therefore, for any unitary \(A_0\)
acting on the plane at index \(00\),
\[
 \E\one_{Q_0}\norm{A_0\rho_iA_0^*-\rho_i}_1
 \le2r^{3/2}\E\one_{Q_0}\norm{P_R\gamma_i}_{\HS}
 \le\kappa/256.
\]
Here the trace norm is at most \(r^{3/2}\) times the Frobenius norm
on \(r^3\)-by-\(r^3\) matrices.

We use Lemma~\ref{matrix:purification}, proved in
Appendix~\ref{matrix:section}:
\[
       \min_{D\ {\rm unitary}}\norm{UZ-ZD}_{\HS}^2
           \le\norm{UZZ^*U^*-ZZ^*}_1.
\]
For each \(d\in Q\), fix an orthonormal basis of the plane \(R(d)\),
and let \(A\) and \(B\) be the sign change and the swap of the two basis
vectors, so that \(AB=-BA\); we use them on \(R(d_{00})\). Applied to \(Z_{01}(\xi)\), this inequality gives an
action \(U_{01}\) on index \(01\) with
\[
             \E\one_{Q_0}\norm{(A_0-U_{01})\xi}^2\le\kappa/256.
\]
Applied to \(Z_{10}(\xi)\), it gives an action \(V_{10}\) with the
same bound for \(B_0-V_{10}\). These actions may depend on the
rectangle; their indices are disjoint, so they commute pointwise.
Commuting them past the plane actions and using the triangle inequality,
then \eqref{eq:xi-mass}, gives
\[
 2\sqrt\kappa
 \le\norm{\one_{Q_0}(A_0B_0-B_0A_0)\xi}_2
 \le2\left(\sqrt{\kappa/256}+\sqrt{\kappa/256}\right)
 =\sqrt\kappa/4.
\]
This contradiction proves the lemma.
\end{proof}

\subsection{Selecting a polynomial number of tests}

The detector can be converted into a short list that works for
every plane on almost every diagonal. We use a bounded potential
on the real Hilbert space of Hermitian matrices.

\begin{lemma}[Covariance selection]\label{lem:selection}
Suppose every field in a class \(\mathcal X\) is Hermitian and has
Frobenius norm at most one. Assume that \(\mathcal X\) has the
detection property of Lemma~\ref{lem:detector} with parameters
\(q_0,\nu\): whenever \(Q\subseteq G\) has \(\Prob(Q)\ge q_0\) and
\(R(d)\) is a rank-two projection for each \(d\in Q\), some
\(X\in\mathcal X\) satisfies \eqref{eq:detector-conclusion}.
One can select \(m\) fields \(X_1,\ldots,X_m\) from the class, where
\[
                  m\le\left\lceil8r^2\nu^{-4}\right\rceil+1,
\]
such that, outside a set of \(d\)'s of measure less than \(q_0\),
every rank-two projection \(R\) satisfies
\begin{equation}\label{eq:covariance-nondegenerate}
                 \sum_{j=1}^m\norm{D_RV_{X_j}(d)}_{\HS}^2
                         >\nu^2.
\end{equation}
\end{lemma}

\begin{proof}
Work in the real Hilbert space \(\mathcal H=\Herm_r\), with
Frobenius inner product; its dimension is \(r^2\).
For an existing list, let
\[
 v_j(d)=V_{X_j}(d),\qquad
 T(d)=\sum_j v_j(d)\otimes v_j(d).
\]
All \(v_j\) have norm at most one. Set \(t=\nu^2\), and use the
bounded potential
\[
 \Psi(T)=\Tr_{\mathcal H}\bigl(T(T+tI)^{-1}\bigr)
        =r^2-t\Tr_{\mathcal H}(T+tI)^{-1},
             \qquad 0\le\Psi(T)\le r^2.
\]
The trace here is an operator trace on \(\mathcal H\).

Let \(Q\) consist of the \(d\)'s admitting a plane \(R\) with
\(\Tr_{\mathcal H}(D_RT(d))\le t\). This trace is exactly
\(\sum_j\norm{D_Rv_j(d)}^2\). If \(\Prob(Q)\ge q_0\), choose
such a plane at each \(d\in Q\), and use the detector to obtain a
new field \(v=V_X\) for which
\[
                         \E\one_Q\norm{D_Rv}>\nu.
\]
Fix \(d\in Q\), and write \(A=T+tI\),
\(a=v^*A^{-1}v\). The rank-one inverse identity
\[
 (A+vv^*)^{-1}=A^{-1}
                -\frac{A^{-1}vv^*A^{-1}}{1+v^*A^{-1}v},
\]
verified by multiplying by \(A+vv^*\), gives
\begin{equation}\label{eq:potential-increment}
       \Psi(T+v\otimes v)-\Psi(T)
               =\frac{t\,v^*A^{-2}v}{1+a}.
\end{equation}
If \(D_Rv\ne0\), take \(u=D_Rv/\norm{D_Rv}\).
Then \(u^*Au\le2t\), so Cauchy--Schwarz in the \(A\)-metric gives
\[
       a\ge\frac{|\ip{u}{v}|^2}{u^*Au}
          \ge\frac{\norm{D_Rv}^2}{2t}.
\]
Also \(v^*A^{-2}v\ge a^2\), since \(\norm v\le1\), and
\(a\le t^{-1}\). As \(t\le1\), \eqref{eq:potential-increment} is
at least
\[
                    \frac{t^2a^2}{2}
                         \ge\frac{\norm{D_Rv}^4}{8}.
\]
This remains valid when \(D_Rv=0\). The increment is nonnegative
at all other \(d\)'s. Jensen or H\"older therefore gives
\[
 \E\bigl(\Psi(T+v\otimes v)-\Psi(T)\bigr)
      \ge\tfrac18\E\one_Q\norm{D_Rv}^4>\nu^4/8.
\]
The potential is at most \(r^2\), so after the asserted number of
additions we must have \(\Prob(Q)<q_0\). This is the conclusion.
\end{proof}

\subsection{A polynomial bound for small eigenvalue gaps}

For a Hermitian matrix of size at least two, \(\mingap\) denotes
the least difference between adjacent eigenvalues, in increasing
order and counted with multiplicity.
The discriminant is useful for identifying a measure-zero exceptional
set, but its degree need not appear in a quantitative small-gap bound.
Convex eigenvalue sums give the following bound.

\begin{lemma}[Small-gap bound]\label{lem:gap}
Let \(F_1,\ldots,F_m\) be Hermitian \(r\)-by-\(r\) matrices,
\(\norm{F_i}_{\op}\le1\), with \(r\ge2\). Suppose that, for every
rank-two orthogonal projection \(R\),
\[
                    \sum_i\norm{D_RF_i}_{\HS}^2\ge\nu^2.
\]
For independent uniform \(t_i\in[-1,1]\), put
\(H(t)=\sum_i t_iF_i\). Then, for every \(\epsilon>0\),
\begin{equation}\label{eq:gap-bound}
             \Prob_t(\mingap H(t)\le\epsilon)
                   \le\frac{4mr^2\epsilon}{\nu^2}.
\end{equation}
\end{lemma}

\begin{proof}
\par\medskip\noindent\textbf{Simple spectrum almost everywhere.}\quad
The real span of the \(F_i\) contains a simple-spectrum matrix.
Here is an elementary proof. On the compact set of Hermitian matrices
\(M\) with spectrum \(1,\ldots,r\), maximize
\(\sum_i(\Tr(MF_i))^2\), and put
\(H=\sum_i\Tr(MF_i)F_i\). Comparing the maximum with any other
matrix \(M'\) in that set gives
\begin{equation}\label{separation:simple-max}
 2\Tr((M-M')H)
       \ge\sum_i\bigl(\Tr((M'-M)F_i)\bigr)^2.
\end{equation}
In particular, \(M\) maximizes the linear pairing with \(H\).
Take an orthonormal eigenbasis \(u_1,\ldots,u_r\) of \(M\), with
\(Mu_j=ju_j\). On the plane spanned by \(u_j,u_k\), \(j<k\),
replace the restriction of \(M\) by
\(jR+(k-j)ww^*\), where \(R\) is the orthogonal projection onto that
plane and \(w\) is any unit vector in it; the resulting matrix \(M'\)
again has spectrum \(1,\ldots,r\).
Linear maximality says that \(u_k\) maximizes the Rayleigh quotient
of the compressed \(H\). Hence its off-diagonal entry is zero and
its diagonal entries are ordered. Applying this to every pair
shows that \(H\) is diagonal in this basis, say with
\(h_1\le\cdots\le h_r\).

If \(h_j=h_k\), some \(F_i\) has nonscalar compression to their
plane, by the hypothesis of the lemma. Choose \(w\) there so that
\(w^*F_iw\ne u_k^*F_iu_k\), and use the same modification \(M'\).
The left side of \eqref{separation:simple-max} is zero and the right
side is positive, a contradiction. Thus \(H\) has simple spectrum.

The discriminant of the characteristic polynomial of
\(\sum_i t_iF_i\) is consequently a nonzero polynomial in \(t\).
Its zero set has Lebesgue measure zero; this elementary fact follows
by induction on the number of variables and Fubini's theorem.
Thus the spectrum is simple almost everywhere. The discriminant
is used only for this null-set assertion, and its degree does not
enter any estimate below.

\par\medskip\noindent\textbf{Convex functions controlling gap curvature.}\quad
Write the ordered eigenvalues as
\(\lambda_1\le\cdots\le\lambda_r\), and put
\[
 g_j=\lambda_{j+1}-\lambda_j,\qquad
 S_k=\text{sum of the \(k\) largest eigenvalues},\quad S_0=0,
\]
\[
                  W=\sum_{k=1}^rS_k=\sum_{j=1}^r j\lambda_j.
\]
Each \(S_k\) is convex, since
\(S_k(H)=\max_{\operatorname{rank}P=k}\Tr(PH)\), with the maximum
over orthogonal projections. To verify this formula, diagonalize
\(H\). The numbers \(P_{jj}\) belong to \([0,1]\) and sum to
\(k\), so their weighted eigenvalue sum is at most the sum of the
\(k\) largest eigenvalues; the corresponding spectral projection
attains it.
On a line in any coefficient \(t_i\), its second derivative is
therefore a nonnegative Radon measure. The identity
\[
                   g_j=2S_{r-j}-S_{r-j-1}-S_{r-j+1}
\]
implies, as measures on that line,
\begin{equation}\label{eq:curvature-measure}
                   \sum_{j=1}^{r-1}|D^2g_j|\le4D^2W.
\end{equation}
The minimum--maximum formula
\(\lambda_j(H)=\min_{\dim V=j}\max_{v\in V,\,\norm v=1}v^*Hv\)
gives \(|\lambda_j(H+sF_i)-\lambda_j(H+tF_i)|\le|s-t|\).
Thus \(|\lambda_j'|\le1\), and hence
\begin{equation}\label{eq:line-lipschitz}
       \sum_j|g_j'|\le2r,\qquad |W'|\le r(r+1)/2\le r^2.
\end{equation}
In particular, the total mass of \(D^2W\) on a coefficient interval
\((-1,1)\) is at most \(2r^2\).

\par\medskip\noindent\textbf{Gradient mass where a gap is small.}\quad
On a coefficient line set \(h_j=\min(g_j,\epsilon)\).
The gaps are Lipschitz differences of convex functions, so \(g_j'\)
is locally of bounded variation. The product rule for the continuous
Lipschitz function \(h_j\) and the BV function \(g_j'\) gives
\[
 \int_{-1}^1\one_{\{g_j<\epsilon\}}(g_j')^2\,dt_i
    =[h_jg_j']_{-1}^1-\int_{(-1,1)}h_j\,d(g_j').
\]
Interior one-sided derivatives are used at the endpoints. The chain rule
on the level \(g_j=\epsilon\) causes no extra term: a Lipschitz
function has derivative zero almost everywhere on a level set.
The same formula follows by smoothing the convex \(S_k\) and passing
to the limit.

Sum over \(j\). By \eqref{eq:line-lipschitz}, the absolute boundary
contribution is at most \(4r\epsilon\). By
\eqref{eq:curvature-measure}, the absolute measure contribution is
at most \(8r^2\epsilon\). Divide by two for uniform measure on the
line, average the other coordinates, and sum over \(i\). We obtain
\begin{equation}\label{eq:gradient-mass}
 \E_t\sum_j\one_{\{g_j<\epsilon\}}
                 \sum_i(\partial_i g_j)^2
                   \le \epsilon m(2r+4r^2).
\end{equation}

\par\medskip\noindent\textbf{Off-diagonal mass where a gap is small.}\quad
Since the discriminant is a nonzero polynomial, for almost every
choice of the other coefficients it does not vanish identically on a
given coefficient line, and then it has only finitely many zeros on
that line. We discard the null set of remaining lines; this does not
affect any average in this proof. At a simple-spectrum point choose
orthonormal eigenvectors \(u_j\).
Differentiating the eigenvalue equation gives
\[
 \partial_i\lambda_j=u_j^*F_iu_j,\qquad
 \partial_{ii}\lambda_j
       =2\sum_{k\ne j}
                 \frac{|u_k^*F_iu_j|^2}{\lambda_j-\lambda_k}.
\]
Indeed, the component of \(\partial_i u_j\) along \(u_k\) is
\((u_k^*F_iu_j)/(\lambda_j-\lambda_k)\).
Consequently
\begin{equation}\label{eq:W-hessian}
        \partial_{ii}W
            =2\sum_{a<b}(b-a)
                 \frac{|u_a^*F_iu_b|^2}{\lambda_b-\lambda_a}.
\end{equation}
Every term is nonnegative. Therefore
\[
 2\sum_j\one_{\{g_j<\epsilon\}}|u_j^*F_iu_{j+1}|^2
                       \le\epsilon\,\partial_{ii}W.
\]
The integral of the classical Hessian density is bounded by that
of the full positive second-derivative measure. Its average on a
coefficient line is at most \(r^2\), so
\begin{equation}\label{eq:offdiag-mass}
 2\E_t\sum_j\one_{\{g_j<\epsilon\}}
                 \sum_i|u_j^*F_iu_{j+1}|^2
                       \le\epsilon mr^2.
\end{equation}

For the plane spanned by \(u_j,u_{j+1}\), the hypothesis says exactly
\[
 \nu^2\le
       \frac12\sum_i(\partial_i g_j)^2
                     +2\sum_i|u_j^*F_iu_{j+1}|^2.
\]
Sum over the small gaps, integrate, and use
\eqref{eq:gradient-mass}--\eqref{eq:offdiag-mass}:
\[
 \nu^2\,\E_t\#\{j:g_j<\epsilon\}
            \le\epsilon m(r+3r^2)\le4\epsilon mr^2.
\]
The probability of a small gap is at most the expected number of
small gaps. This proves \eqref{eq:gap-bound} with a strict threshold;
apply that result to decreasing thresholds above \(\epsilon\) to
obtain the displayed non-strict version.
\end{proof}

\begin{corollary}[A covariant field with polynomial gaps]\label{cor:field-gap}
Let \(0<\eta<1\). Apply Lemma~\ref{lem:detector} with
\(q_0=\eta/2\) and any admissible \(\kappa\), and then
Lemma~\ref{lem:selection}.
There are coefficients \(t_i\in[-1,1]\) such that
\[
 X=\frac1m\sum_{i=1}^m t_iX_i,\qquad A_*=\Pi X
\]
satisfy \(\norm{X}_{\HS},\norm{A_*}_{\HS}\le1\), the covariance
identity for \(A_*\), and
\[
 \Prob_z(\mingap A_*(z)\le\gamma)<\eta,\qquad
                   \gamma=\frac{\eta\nu^2}{16m^2r^2}.
\]
In particular, if \(\kappa^{-1}\) is polynomial in
\(\delta^{-1},\eta^{-1}\), then so is \(\gamma^{-1}\).
\end{corollary}

\begin{proof}
Outside an exceptional set of \(d\)'s of measure less than \(\eta/2\),
the matrices \(F_i(d)=V_{X_i}(d)\) satisfy the hypothesis of
Lemma~\ref{lem:gap}. They have Frobenius, hence operator, norm at
most one. Apply that lemma with threshold
\(\epsilon=m\gamma=\eta\nu^2/(16mr^2)\).
The expected measure of additional bad diagonals is at most \(\eta/4\).
Some choice of coefficients therefore has total bad measure less
than \(3\eta/4<\eta\).
The eigenvalues of \(A_*(z)\) are those of
\(m^{-1}\sum_i t_iF_i(d)\). Finally, the displayed formulas for
\(\nu,m,\gamma\) involve only fixed powers of
\(\kappa^{-1},r,\eta^{-1}\).
\end{proof}

\subsection{Step approximations to the separated field}

We next record the rectangular complexity of the chosen field. The
point of keeping a complete partition table in the detector is that
its size enters only through its logarithm in these estimates.

For the fixed combination in Corollary~\ref{cor:field-gap}, approximate
every \(X_i\) to error \(e\) using \eqref{eq:large-class-complexity}
and refine its \(m\) pairs of partitions. The resulting Hermitian
contraction approximates \(X\) with \(L^2\) error at most \(e\), and
\begin{equation}\label{eq:sum-complexity}
 L_{\rm sum}(e)\le[K^3(C/e)^4]^m,\qquad
 \log L_{\rm sum}(e)\le m\bigl(3\log K+C\log(C/e)\bigr).
\end{equation}
All fields \(X_i,X,A_*\) remain fixed as the requested precision
varies.

To approximate
\[
                A_*(z)=\E_h\sigma_h(z)^*X(T_hz)\sigma_h(z),
\]
suppose \(e\ge16\zeta\). Use the prescribed unitary step
approximation to \(\sigma_h\) and a Hermitian contraction step
approximation to \(X\) at accuracy \(e/8\). Changing the
three factors costs at most \(2\zeta+e/8\le e/4\) in \(L^2\).
Each new summand is Hermitian with Frobenius norm at most one.
A suitable sample of \(O(e^{-2})\) shifts costs at most another
\(e/4\). Refine the partitions and translated partitions for these
shifts. The resulting Hermitian contraction has error at most \(e\),
with class bound satisfying
\begin{equation}\label{eq:A-complexity}
 \log L_A(e)\le
 Ce^{-2}\left[
       m\bigl(\log K+\log(C/e)\bigr)
                       +\log(2L)\right].
\end{equation}

Suppose \(\kappa^{-1},\eta^{-1},e^{-1},\zeta^{-1}\) are
polynomial in \(\delta^{-1}\).
Then \(\varepsilon^{-1},\nu^{-1},m,\gamma^{-1}\) are polynomial,
\(\log K\) is polynomial by \eqref{eq:K-bound}, and the right
side of \eqref{eq:A-complexity} is polynomial. This is the bound
needed to control the eigenvectors.

\section{Translation in a controlled eigenbasis}\label{eigen:section}

We now turn the separated Hermitian field into scalar phases. The
covariance law transports each ordered eigenline to the corresponding
eigenline at the translated point. Once a unit vector has been chosen
on each line, this transport is multiplication by a scalar of modulus
one. The main issue is to make the choices compatible with rectangular
step approximation.

Two elementary observations will be useful. The first provides a
threshold which remains useful at every later approximation scale.
The second controls the movement of a simple eigenline.

\begin{lemma}[A threshold with little nearby mass]\label{eigen:threshold}
Let \(Y_1,\ldots,Y_N\) be real random variables, and let \(I\) be an
interval of length \(0<l\le1\). There exists \(v\in I\) such that,
simultaneously for every \(s>0\),
\[
       \sum_{i=1}^N\Prob(|Y_i-v|\le s)
                    \le \frac{32N}{l}\sqrt{s}.
\]
\end{lemma}

\begin{proof}
Integrating on the two sides of a fixed real number \(y\) gives
\(\int_I|y-v|^{-1/2}\,dv\le4\sqrt l\). Averaging in \(v\) and
then in the random variables therefore gives a choice with
\[
       \sum_i\E|Y_i-v|^{-1/2}\le4N/\sqrt l.
\]
On the event \(|Y_i-v|\le s\), the integrand is at least
\(s^{-1/2}\). Multiplication by \(\sqrt s\), followed by summation,
proves the assertion, with room in the stated constant. The same
choice of \(v\) works for every \(s\).
\end{proof}

\begin{lemma}[Movement of an eigenline]\label{eigen:projection}
Suppose that \(H,H'\in\Herm_r\) have distinct eigenvalues, and that
the gaps between consecutive eigenvalues of both matrices are at
least \(\gamma/2\). Let \(P_j(H)\) denote the rank-one orthogonal
projection onto the \(j\)th eigenline, with eigenvalues counted in
increasing order. Then
\[
       \norm{P_j(H)-P_j(H')}_{\op}
                \le \frac8\gamma\norm{H-H'}_{\op}.
\]
\end{lemma}

\begin{proof}
Put \(w=\norm{H-H'}_{\op}\). The ordered eigenvalues of \(H\) and
\(H'\) differ by at most \(w\). To see this directly, the spectral
theorem gives
\[
 \lambda_j(H)=\min_{\dim V=j}\ \max_{\substack{u\in V\\\norm u=1}}
                                      u^*Hu.
\]
Indeed, the span of the first \(j\) eigenvectors gives the upper
bound, and every \(j\)-dimensional space intersects the span of the
last \(r-j+1\) eigenvectors nontrivially, giving the lower bound.
Changing \(H\) to \(H'\) changes each Rayleigh quotient by at most
\(w\), proving the displacement assertion.

If \(w<\gamma/8\), write \(\xi=\lambda_j(H')\), and take a unit
eigenvector \(u'\) for \(\xi\). Every eigenvalue of \(H\) with index
different from \(j\) is at distance at least \(3\gamma/8\) from
\(\xi\). Since
\(\norm{(H-\xi I)u'}\le w\), expansion in an eigenbasis of \(H\)
gives
\[
                  \norm{(I-P_j(H))u'}\le\frac{8w}{3\gamma}.
\]
For unit vectors \(u,u'\), the difference of the projections onto
their spans has operator norm
\(\sqrt{1-|u^*u'|^2}=\norm{(I-uu^*)u'}\). This follows by writing
the two projections in the plane spanned by \(u,u'\); their
difference has eigenvalues
\(\pm\sqrt{1-|u^*u'|^2}\) on that plane and is zero outside it.
This proves the desired estimate when \(w<\gamma/8\). Otherwise,
the norm of the difference of two orthogonal projections is at
most one, which is at most \(8w/\gamma\).
\end{proof}

The following proposition records both the exact scalarization and
the approximation estimate we need. Its hypotheses refer to just
one prescribed approximation of the row and the cocycle. In the
application, the separated field and its approximants are supplied
by Corollary~\ref{cor:field-gap} and \eqref{eq:A-complexity}.

\begin{proposition}[Scalarization at a prescribed accuracy]
\label{eigen:scalarization}
Let \(r\ge2\), \(0<\gamma\le1\), and \(0<\eta<1\). Suppose that
\(A_*:G^2\to\Herm_r\) has Frobenius norm at most one and satisfies
\[
 A_*(T_hz)=\sigma_h(z)A_*(z)\sigma_h(z)^*,\qquad
              \Prob_z(\mingap A_*(z)\le\gamma)<\eta.
\]
Here \(\sigma_h\) is a unitary cocycle, and
\(\Phi:G^2\to U(r)\) satisfies
\(\Phi(T_hz)=\sigma_h(z)\Phi(z)\). Let
\(\mathcal R(z)=\lambda\ell(z)\) be a row of Euclidean norm at
most one. Suppose that \(\mathcal R\) and \(\sigma_h\) have,
respectively, a contraction row approximant and unitary matrix
approximants with errors
\[
 \norm{\mathcal R-\mathcal R'}_{L^2_z}\le\zeta,\qquad
 \norm{\sigma-S}_{L^2_{h,z}(\HS)}\le\zeta,
\]
whose vertex partitions have at most \(L\ge2\) classes. The
partitions for \(S_h\) may depend on \(h\). Suppose also that,
for \(16\zeta\le a\le1\), the field \(A_*\) has a rectangular
step approximant of \(L^2\) Frobenius error at most \(a\) and
class bound
\begin{equation}\label{eigen:A-bound}
 \log L_A(a)\le Ca^{-2}
 \left[m\bigl(\log K+\log(C/a)\bigr)+\log(2L)\right],
 \qquad K\ge2,\quad m\ge1.
\end{equation}

There is a translation-invariant set \(E\subseteq G^2\), with
\(\Prob(E^c)<\eta\), a unitary field \(U\), phases
\(\phi_1,\ldots,\phi_r\), and a unitary matrix \(W(d)\) depending
only on the diagonal \(d=a-b\), such that
\begin{equation}\label{eigen:factorization}
 \Phi^0(z)=U(z)\diag(\phi_1(z),\ldots,\phi_r(z))W(d).
\end{equation}
Here \(\Phi^0\) agrees with \(\Phi\) on \(E\) and is the identity
on \(E^c\). These exact objects are fixed independently of the
accuracy requested below.

For \(0<t\le1/2\), define
\begin{equation}\label{eigen:accuracy}
 \theta(t)=\left(\frac{t\gamma}{10^7(r+1)^4}\right)^8,
 \qquad d_*(t)=\frac{\gamma\theta(t)t}{10^4(r+1)^3},
 \qquad a(t)=\frac{t\,d_*(t)}{100(r+1)}.
\end{equation}
Let \(0<e\le1/2\), and suppose that
\begin{equation}\label{eigen:precision-condition}
             \zeta\le\min\left\{\frac e{100},
                                      \frac{a(e/100)}{16}\right\}.
\end{equation}
Then each coefficient and each multiplicative increment
\[
 c_j(z)=\one_E(z)\mathcal R(z)U_j(z),\qquad
 \rho_{j,h}(z)=\phi_j(z)\overline{\phi_j(T_hz)}
\]
have one-bounded rectangular step approximants \(c'_j\) and
\(\rho'_{j,h}\) such that
\begin{equation}\label{eigen:scalar-errors}
 \norm{c_j-c'_j}_{L^2_z}\le e,\qquad
 \norm{\rho_j-\rho'_j}_{L^2_{h,z}}\le e.
\end{equation}
A common bound for their number of classes per vertex is
\begin{equation}\label{eigen:class-bound}
 K_*(e)=\max\{2,L L_A(a(e/100))^2\}.
\end{equation}
In particular, \(\log K_*(e)\) is bounded by a polynomial with
absolute coefficients and degree in
\[
              r,\ \gamma^{-1},\ e^{-1},\ m,\ \log K,\ \log(2L).
\]
\end{proposition}

\begin{proof}
\par\medskip\noindent\textbf{Choosing the good diagonals.}\quad
Write \(g(z)=\mingap A_*(z)\). Unitary covariance makes \(g\)
constant on each diagonal. Apply Lemma~\ref{eigen:threshold} with
the interval \([\gamma/2,\gamma]\), and choose \(v_*\) such that
\begin{equation}\label{eigen:gap-threshold}
          \Prob(|g-v_*|\le s)\le(64/\gamma)\sqrt s
                    \qquad(s>0).
\end{equation}
Set \(E=\{g>v_*\}\). This set is translation-invariant and
\(E^c\subseteq\{g\le\gamma\}\), so \(\Prob(E^c)<\eta\).
On \(E^c\), replace \(A_*,\Phi,\sigma_h\) by
\(D_0=\diag(1,\ldots,r),I,I\), respectively, and denote the
resulting fields by \(A,\Phi^0,\sigma_h^0\). Since \(E\) is
invariant, they retain the identities
\begin{equation}\label{eigen:modified-covariance}
 A(T_hz)=\sigma_h^0(z)A(z)\sigma_h^0(z)^*,\qquad
 \Phi^0(T_hz)=\sigma_h^0(z)\Phi^0(z).
\end{equation}
The modified \(\sigma^0\) is still a cocycle. Every eigenvalue gap
of \(A\) is at least \(\gamma/2\).

\par\medskip\noindent\textbf{Choosing unit vectors on the eigenlines.}\quad
For the standard coordinate vectors \(e_i\), the lengths
\(Y_{ji}(z)=\norm{P_j(A(z))e_i}\) satisfy
\[
                  \sum_{i=1}^rY_{ji}(z)^2=\Tr P_j(A(z))=1.
\]
Use Lemma~\ref{eigen:threshold} for these \(r^2\) real random
variables on the interval
\([1/(3\sqrt r),1/(2\sqrt r)]\). There is a common threshold
\(v_p\) in that interval with
\begin{equation}\label{eigen:pivot-threshold}
 \sum_{j,i}\Prob(|Y_{ji}-v_p|\le s)
                            \le192r^{5/2}\sqrt s.
\end{equation}
For each \(j,z\), choose the first index \(i\) for which
\(Y_{ji}(z)>v_p\), and define
\begin{equation}\label{eigen:pivots}
              U_j(z)=\frac{P_j(A(z))e_i}{\norm{P_j(A(z))e_i}}.
\end{equation}
Such an index exists because the largest of these lengths is at
least \(1/\sqrt r\). The columns \(U_j\) form a unitary matrix
\(U\).

The covariance in \eqref{eigen:modified-covariance} preserves the
ordering of the eigenlines. Consequently there are unique phases
\(s_{j,h}\) such that
\begin{equation}\label{eigen:diagonal-cocycle}
 \sigma_h^0(z)U_j(z)=s_{j,h}(z)U_j(T_hz),\qquad
 (T_hU)^*\sigma_h^0U=\diag(s_{1,h},\ldots,s_{r,h}).
\end{equation}
They obey
\(s_{j,h+k}(z)=s_{j,h}(T_kz)s_{j,k}(z)\), by the cocycle law
for \(\sigma^0\). Put
\[
 V(z)=U(z)^*\Phi^0(z),\qquad W(d)=V(d,0),\qquad
                  \phi_j(a,b)=s_{j,b}(a-b,0).
\]
The \(j\)th row of \(V(T_hz)\) equals \(s_{j,h}(z)\) times the
\(j\)th row of \(V(z)\). Taking the translation from \((d,0)\)
to \((a,b)\) proves \eqref{eigen:factorization}. The scalar
cocycle identity also gives
\begin{equation}\label{eigen:phase-increments}
       \phi_j(T_hz)=s_{j,h}(z)\phi_j(z),\qquad
                           \rho_{j,h}(z)=\overline{s_{j,h}(z)}.
\end{equation}
This fixes all the exact objects in the proposition.

\par\medskip\noindent\textbf{Approximating the eigenvectors.}\quad
Fix \(0<t\le1/2\) with \(a(t)\ge16\zeta\), and abbreviate the
three quantities in \eqref{eigen:accuracy} by \(\theta,d_*,a\).
Take a rectangular step approximant \(A'\) to \(A_*\), with
\(L^2\) Frobenius error at most \(a\), on partitions with at most
\(L_A(a)\) classes each. Call a point \(z\) good if all of the
following conditions hold:
\[
 \norm{A_*(z)-A'(z)}_{\op}\le d_*,\qquad
 |g(z)-v_*|>\theta,\qquad
 |Y_{ji}(z)-v_p|>\theta\quad\hbox{for every }j,i.
\]
By \eqref{eigen:gap-threshold}, \eqref{eigen:pivot-threshold},
the union bound, and Chebyshev's inequality (using
\(\norm{\cdot}_{\op}\le\norm{\cdot}_{\HS}\)), the proportion of
points which are not good is at most
\begin{equation}\label{eigen:bad-points}
 b_t:=\left(\frac{64}{\gamma}+192r^{5/2}\right)\sqrt\theta
                 +\frac{a^2}{d_*^2}
                         \le\frac{t^2}{1000r}.
\end{equation}
For completeness, the coefficient of \(\sqrt\theta\) is at most
\(256(r+1)^3/\gamma\). Its contribution is therefore at most
\(256t^4\gamma^3/[10^{28}(r+1)^{13}]\), which is less than
\(t^2/(2000r)\). The other contribution is
\(t^2/[10^4(r+1)^2]\), also at most \(t^2/(2000r)\).

Consider two good points \(z,z'\) in the same cell of the pair
of partitions for \(A'\). Their matrices \(A_*\) differ in
operator norm by at most \(2d_*\). The ordered eigenvalues
therefore differ by at most \(2d_*\), and the minimum consecutive
gaps differ by at most \(4d_*<\theta\). Since both gaps are more
than \(\theta\) from \(v_*\), the two points have the same membership
in \(E\).

If both points lie outside \(E\), their modified matrices \(A\)
are equal. If both lie in \(E\), Lemma~\ref{eigen:projection}
gives
\[
             \norm{P_j(A(z))-P_j(A(z'))}_{\op}
                          \le16d_*/\gamma<\theta.
\]
Thus the comparison of every \(Y_{ji}\) with \(v_p\) has the same
outcome at the two points. In particular, each column in
\eqref{eigen:pivots} uses the same coordinate index at both points.
For nonzero vectors \(v,w\) with norms at least \(b>0\),
\[
 \left\|\frac v{\norm v}-\frac w{\norm w}\right\|
  \le\frac{\norm{v-w}}{\norm v}
       +\frac{|\norm w-\norm v|}{\norm v}
  \le\frac2b\norm{v-w}.
\]
Here \(b=1/(3\sqrt r)\). Hence each corresponding pair of
columns differs by at most \(96\sqrt r\,d_*/\gamma\), and
\begin{equation}\label{eigen:same-cell}
                  \norm{U(z)-U(z')}_{\HS}
                           \le96r d_*/\gamma<t/10.
\end{equation}

In every cell containing a good point, choose one such point and
use its values of \(U\) and \(\one_E\) throughout the cell. In a
cell containing no good point, use \(I\) and \(0\). This gives a
unitary step field \(U'\) and a \(\{0,1\}\)-valued step field
\(e'\), on the same partitions as \(A'\). At good points the
indicator is correct and the unitary error is less than \(t/10\).
At all other points those errors are at most \(1\) and
\(2\sqrt r\). It follows from \eqref{eigen:bad-points} that
\begin{equation}\label{eigen:basis-errors}
 \norm{\one_E-e'}_{L^2_z}\le\sqrt{b_t}<t,\qquad
 \norm{U-U'}_{L^2_z(\HS)}
                    \le t/10+2\sqrt r\sqrt{b_t}<t.
\end{equation}
No additional partition refinement was used.

\par\medskip\noindent\textbf{The scalar approximants and their complexity.}\quad
For the requested accuracy \(e\), use the preceding construction
with \(t=e/100\). Condition \eqref{eigen:precision-condition}
ensures both that \(a(t)\ge16\zeta\) and that \(\zeta\le t\).
Set
\[
                         c'_j=e'\mathcal R'U'_j.
\]
All factors are contractions, so \(|c'_j|\le1\). Changing one
factor at a time, and using \eqref{eigen:basis-errors}, gives
\(\norm{c_j-c'_j}_2\le2t+\zeta\le3t<e\).

For the increments, form the unitary matrix
\[
              Q_h=(T_hU')^*\bigl(e'S_h+(1-e')I\bigr)U'.
\]
The middle factor is unitary because \(e'\) takes only the values
zero and one. Its difference from \(\sigma_h^0\) has operator
norm at most
\[
                    \norm{S_h-\sigma_h}_{\op}
                                  +2|e'-\one_E|.
\]
Translation preserves uniform measure, so the two outside factors
each contribute at most \(t\) to the joint \(L^2_{h,z}\) operator
norm error. Thus
\[
 \norm{Q-(T_hU)^*\sigma_h^0U}_{L^2_{h,z}(\op)}
                          \le\zeta+4t\le5t<e.
\]
Take
\(\rho'_{j,h}=\overline{(Q_h)_{jj}}\). A diagonal entry of a
unitary matrix has modulus at most one, and
\eqref{eigen:diagonal-cocycle}--\eqref{eigen:phase-increments}
now prove \eqref{eigen:scalar-errors}. In particular,
\(\E_h\norm{\rho_{j,h}-\rho'_{j,h}}_{L^2_z}\le e\), by
Cauchy--Schwarz.

For \(c'_j\), refine the partitions for \(U',e'\) by those for
\(\mathcal R'\). This gives at most \(L L_A(a)\) classes per
vertex. For \(\rho'_{j,h}\), refine the partitions for \(U',e'\),
their translates by \(h\), and the partitions for \(S_h\). This
gives at most \(L L_A(a)^2\) classes per vertex, proving
\eqref{eigen:class-bound}. Finally, the exact formulas in
\eqref{eigen:accuracy} give
\begin{equation}\label{eigen:accuracy-polynomial}
                  a(t)^{-1}
                    =10^{62}(r+1)^{36}t^{-10}\gamma^{-9}.
\end{equation}
Combining this identity with \eqref{eigen:A-bound} yields
\[
 \log K_*(e)\le
 Ca(e/100)^{-2}
 \left[m\bigl(\log K+\log(C/a(e/100))\bigr)+\log(2L)\right],
\]
after increasing the absolute constant. This is the asserted
polynomial bound.
\end{proof}

The construction used the row and cocycle approximations only at
their prescribed accuracy \(\zeta\). The thresholds were chosen
before any request for \(e\), so the exact phases and coefficients
remain fixed. Whenever the later scalar argument calls for one
accuracy satisfying \eqref{eigen:precision-condition}, the displayed
class bound supplies it without requiring a new choice of coordinates.

\section{Scalar phases on products of cosets}\label{scalar:section}

The preceding construction reduces the problem to scalar phases whose
simultaneous increments have controlled rectangular complexity.  We now
explain how to recover a scalar phase from those increments.  The useful
local domains are products of two cosets of one subspace.  Such a product
meets each relevant diagonal in the same number of points, so a local
approximation can be transported along the whole diagonal.

Recall from \eqref{prelim:test} that, in the reflected coordinates,
a \emph{test} is a function
\[
             u(a)v(b)w(a-b)\ep(B(a,b)),
\]
with one-bounded \(u,v,w\) and a bilinear form \(B\).
The \emph{cost} of an expansion \(\sum_j\lambda_j T_j\) into tests
is \(\sum_j|\lambda_j|\).  Costs multiply when expansions are
multiplied, because a product of tests is again a test.
Multiplication by a one-bounded function of \(a-b\) does not increase
cost.  Simultaneous translation also preserves the class of tests:
\[
 B(a+h,b+h)=B(a,b)+B(a,h)+B(h,b)+B(h,h),
\]
and the last three terms are absorbed into the one-variable factors.

A one-bounded \(K\)-step function has an expansion of cost at most
\(K\).  To see this, take the classes \(P\) of its first partition
and choose \(a_P\in P\).  Then
\[
                  h(a,b)=\sum_P\one_P(a)h(a_P,b).
\]
The same observation applies on a product of cosets: extending the two
one-variable factors by zero gives tests on all of \(G^2\).

\subsection{A Fourier lemma for labelled coordinates}

We first establish the Fourier estimate that allows us to pass from
vertex labels to cosets.  For a subspace \(H\le G\), write
\[
 \mathcal I_H F(x_1,\ldots,x_k)
       =\E_{h\in H}F(x_1+h,\ldots,x_k+h).
\]
Each \(x_i\) may range over a different coset of \(H\).  An origin in
each coset identifies its character group with \(H^*\).

\begin{lemma}[The spectrum seen by a partition]\label{scalar:spectrum}
Let \(P\) be a label on \(H\) taking at most \(K\) values, let \(X\)
be uniform on \(H\), and put
\[
 a_P(\xi)^2
     =\E\left|\E\bigl(\ep(\xi(X))\mid P\bigr)\right|^2,
       \qquad \xi\in H^*.
\]
For every linearly independent set \(\Lambda\subseteq H^*\),
\[
                         \sum_{\xi\in\Lambda}a_P(\xi)^2
                                      \le2\log K.
\]
\end{lemma}

\begin{proof}
Fix a nonempty class \(C\), of relative size \(\theta\), and let
\[
 z_\xi=\E\bigl(\ep(\xi(X))\mid X\in C\bigr),\qquad
 M=\sum_{\xi\in\Lambda}|z_\xi|^2.
\]
The real random variable
\[
                Y(X)=\sum_{\xi\in\Lambda}
                     \operatorname{Re}\bigl(\overline{z_\xi}
                                           \ep(\xi(X))\bigr)
\]
has conditional mean \(M\) on \(C\).  On all of \(H\), its summands
are independent and have mean zero: the independent linear forms
\(\xi(X)\) are jointly uniform.

If a mean-zero real random variable \(U\) takes values in
\([-r,r]\), the chord bound for the exponential gives
\(\E e^U\le\cosh r\le e^{r^2/2}\).
Applying this to the summands and using Jensen's inequality on \(C\),
\[
                    e^M\le\E(e^Y\mid X\in C)
                        \le\theta^{-1}\E e^Y
                        \le\theta^{-1}e^{M/2}.
\]
Hence \(M\le2\log(1/\theta)\).
Averaging over the classes gives
\[
 \sum_{\xi\in\Lambda}a_P(\xi)^2
       \le2\sum_C\theta_C\log(1/\theta_C)\le2\log K,
\]
the last inequality following from concavity of the logarithm.
\end{proof}

\begin{lemma}[Common translation and coset approximation]
\label{scalar:fourier}
Let \(C_1,\ldots,C_k\) be cosets of a subspace \(H\le G\), and let
\(|F|\le1\) on \(\prod_i C_i\).  Suppose \(F\) is determined by one
label \(P_i(x_i)\) per coordinate, each with at most \(K\) values.
For \(0<\epsilon<1\), there is a subspace \(H'\le H\) with
\[
              \operatorname{codim}_H H'
                     \le2k^2\epsilon^{-2}\log(2K)
\]
such that averaging \(\mathcal I_HF\) on each product of
\(H'\)-cosets changes it by at most \(\epsilon\) in \(L^2\).
The resulting approximation has modulus at most one.  If \(F\) takes
values in \([0,1]\), so does the approximation.
\end{lemma}

\begin{proof}
For each \(i\), span the frequencies satisfying
\(a_{P_i}(\xi)>\epsilon/\sqrt{k}\).
A basis chosen from this set has at most
\(2k\epsilon^{-2}\log K\) elements by
Lemma~\ref{scalar:spectrum}.  Let \(V\le H^*\) be the sum of these
\(k\) spans, and put \(H'=V^\perp\).
Its codimension has the stated bound.

Expand \(F\) in characters in all \(k\) coordinates.
The average \(\mathcal I_H\) retains precisely the frequencies
\((\xi_1,\ldots,\xi_k)\) with \(\sum_i\xi_i=0\).
Fix all frequencies except the \(i\)-th, and consider the partial
Fourier coefficient
\[
 f_i(x_i)=\E_{x_j,\ j\ne i}
                  F(x_1,\ldots,x_k)
                    \prod_{j\ne i}\overline{\ep(\xi_j(x_j))}.
\]
This is constant on the classes of \(P_i\).
There is only one choice
\(\xi_i=-\sum_{j\ne i}\xi_j\) that survives common translation.
If it lies outside \(V\), averaging within the classes of \(P_i\)
and applying Cauchy--Schwarz gives
\[
 \left|\widehat F(\xi_1,\ldots,\xi_k)\right|
         \le a_{P_i}(\xi_i)\norm{f_i}_2
         \le\frac{\epsilon}{\sqrt{k}}\norm{f_i}_2.
\]
Parseval in the other coordinates gives
\(\sum_{(\xi_j)_{j\ne i}}\norm{f_i}_2^2=\norm F_2^2\le1\).
Thus the squared Fourier mass surviving common translation but
lying outside \(V\) in slot \(i\) is at most \(\epsilon^2/k\).
Summing over the slots costs at most \(\epsilon^2\).

Averaging each coordinate over its \(H'\)-coset retains exactly
the frequencies in \(V\) in every slot.  This proves the error bound.
Both averaging operations preserve the unit disk and the interval
\([0,1]\).
\end{proof}

\subsection{The scalar approximation statement}

For a phase \(\phi:G^2\to\T\), set
\[
       \rho_h(z)=\phi(z)\overline{\phi(T_hz)}.
\]
Thus \(\phi(z)=\rho_h(z)\phi(T_hz)\); the increments are used in
this orientation throughout. For \(h\in G\) we also write
\(\Delta_hg=g\,\overline{T_hg}\) for the simultaneous increment, so
that \(\rho_h=\Delta_h\phi\). When \(g\) is a function of several
vertices (for instance of a rectangle), \(T_h\) translates every
vertex simultaneously.

The following proposition says, roughly, that if every non-negligible
restriction of \(cm\phi\) to a set of diagonals has a cube average
bounded below, then \(cm\phi\) is close to a combination of tests
whose cost is \(p\) raised to a power polynomial in the inverse
accuracy and in the logarithms of the relevant class bounds.

\begin{proposition}[Scalar approximation]\label{scalar:approximation}
Let \(\phi:G^2\to\T\), let
\[
                    |c(a,b)|\le\omega(a-b)\le1,
       \qquad |m(d)|\le1,
\]
and let \(0<s<1\).
Suppose that, for some \(0<\alpha_0\le1\), every restriction
\(m'=m\one_E\), \(E\subseteq G\), satisfies
\begin{equation}\label{scalar:robust}
       \norm{\omega m'}_2\ge s/2
          \quad\Longrightarrow\quad
       D(cm'\phi)^8\ge\alpha_0.
\end{equation}
Put
\begin{equation}\label{scalar:parameters}
 \alpha=\min\{\alpha_0,s^8/8^4\},\qquad
 u=\alpha/8,\qquad
 t=(\alpha/2^{60})^{64},\qquad
 e=t^{16}.
\end{equation}
Suppose that \(c\) and the increments \(\rho_h\) have one-bounded
step approximations \(c_e\), \(c_{s/4}\), and \(g_h\) satisfying
\[
 \norm{c-c_e}_2\le e,\qquad
 \norm{c-c_{s/4}}_2\le s/4,\qquad
 \E_h\norm{\rho_h-g_h}_2\le e,
\]
where \(c_e\) and every \(g_h\) are \(K_e\)-step, \(c_{s/4}\) is
\(K_s\)-step, and \(K_e,K_s\ge2\). The partitions for \(g_h\) may
depend on \(h\). Finally put
\begin{equation}\label{scalar:complexities}
 Q=\lceil e^{-2}\rceil,\qquad
 S=K_e^{2Q},\qquad
 J=\left\lceil(32e^{-2}+144t^{-2})\log(2S)\right\rceil+3.
\end{equation}
Then
\[
                       J\le10^3e^{-4}\log(2K_e),
\]
and \(cm\phi\) has an \(L^2\) approximation of error at most \(s\)
by a finite linear combination of tests of cost at most
\begin{equation}\label{scalar:cost}
                         4K_s\alpha^{-1}p^{2J}SK_e.
\end{equation}
In particular, for an absolute \(C\), the logarithm to base \(p\)
of this cost is at most
\begin{equation}\label{scalar:logcost}
                Ce^{-4}\bigl(\log(2K_e)+\log(2K_s)\bigr).
\end{equation}
\end{proposition}

Only the two displayed approximation accuracies are required.  In
particular, the proposition does not require a family of underlying
phases or coordinate choices that is uniform over all precisions.

We prove the proposition by constructing a local approximation on one
product of cosets, transporting it along its diagonals, and repeating
on the remaining diagonals.  The hypothesis
\eqref{scalar:robust} ensures that every non-negligible remainder
admits another local construction.

\subsection{Choosing four cosets}

The aim of this subsection is to find a product \(R\) of four cosets
of a subspace of polynomial codimension on which the phase of the
rectangle function \(A\) defined below is nearly determined by the
increments \(\rho_h\), and is approximated by a function of bounded
complexity.

Fix a restriction \(m'\) with \(\norm{\omega m'}_2\ge s/2\).
For \(w=(a_0,a_1,b_0,b_1)\), write
\[
 \Xi(w)=\square\phi(w),\qquad
 \Omega(w)=\mathcal I_G\square(c\phi)(w),\qquad
 A(w)=\Xi(w)\overline{\Omega(w)}.
\]
The second factor is invariant under simultaneous translation, so
\[
 |A|=|\Omega|,\qquad
 A=\E_h\square\bigl(\rho_h\,\overline{T_hc}\bigr),\qquad
 \frac{A}{T_hA}=\square\rho_h
       \quad\hbox{where }A\ne0.
\]
The sample-average formula follows by multiplying
\(\phi(z)\overline{(c\phi)(T_hz)}
 =\rho_h(z)\overline{c(T_hz)}\) at the four corners.
In particular, \(|A|\) is invariant.

The rectangle identity gives
\[
 D(cm'\phi)^8
       =\E|A(w)|^2\prod_{i,j=0}^1|m'(a_i-b_j)|^2.
\]
Put \(w_0(a_0,b_0)=|m'(a_0-b_0)|^2\).
Since all the factors have modulus at most one,
\begin{equation}\label{scalar:initialmass}
                    \E w_0\one_{\{|A|\ge u\}}\ge\alpha-u^2.
\end{equation}

In the sample-average formula for \(A\), replace \(\rho_h\) by
\(g_h\) and \(c\) by \(c_e\).  Telescoping the eight factors and
averaging in \(h\) gives \(L^2\) error at most \(8e\).
A suitable average of \(Q\) independent shifts adds error at most
\(Q^{-1/2}\le e\).  We obtain a function \(A'\), of modulus at most
one, with
\begin{equation}\label{scalar:Aprime}
                            \norm{A-A'}_2\le9e.
\end{equation}
For each sampled shift, a vertex needs one label from the partition
for \(g_h\) and one from the translated partition for \(c_e\).
Consequently \(A'\) is determined by at most \(S=K_e^{2Q}\) labels
per vertex.  The two \(a\)-vertices have the same partition, as do
the two \(b\)-vertices.

Apply Lemma~\ref{scalar:fourier} with \(k=4\) to \(|A'|^2\), at
accuracy \(e\).  This gives \(H\le G\), of codimension at most
\(32e^{-2}\log(2S)\), and a function \(\mathcal L\), constant on products of
\(H\)-cosets, with \(0\le\mathcal L\le1\) and
\[
 \norm{\mathcal L-|A|^2}_2
 \le \norm{\mathcal L-\mathcal I_G|A'|^2}_2
       +\norm{\mathcal I_G(|A'|^2-|A|^2)}_2
 \le19e.
\]
Let \(U=\{\mathcal L\ge u^2/2\}\).  Chebyshev's inequality, applied at the
two thresholds \(u^2/2\) and \(u^2/4\), gives
\begin{align}
 \E w_0\one_U
       &\ge\alpha-u^2-(38e/u^2)^2\ge3\alpha/4,
       \label{scalar:Umass}\\
 \Prob\bigl(U\cap\{|A|<u/2\}\bigr)
       &\le(76e/u^2)^2. \label{scalar:Uerror}
\end{align}
The numerical inequality follows from
\eqref{scalar:parameters}; in the estimates below it is enough to
use the much weaker consequence
\[
                         t\le2^{-200}\alpha^8,\qquad e=t^{16}.
\]

We must also control the errors in the increments at the points used
to transport the eventual local approximation.  Define
\[
 Z(z')=\E_h\left|g_h(T_{-h}z')-\rho_h(T_{-h}z')\right|^2.
\]
Since the difference of two one-bounded functions has modulus at most
two,
\[
                 \E Z\le2\E_h\norm{g_h-\rho_h}_2\le2e.
\]

Consider the products of four \(H\)-cosets contained in \(U\) on
which the average of \(w_0\) is at least \(\alpha/2\).
Their union has measure at least \(\alpha/4\), by
\eqref{scalar:Umass}.  On that union the average of
\(\one_{\{|A|<u/2\}}+|A-A'|^2\) is at most
\[
             4\alpha^{-1}\bigl((76e/u^2)^2+81e^2\bigr),
\]
and the average of \(Z(a_0,b_0)\) is at most \(8e/\alpha\).
Markov's inequality, with factor three for each of the two
quantities, therefore supplies
\[
                    R=X_0\times X_1\times Y_0\times Y_1
\]
with \(X_i,Y_j\) cosets of \(H\), such that
\begin{align}
 \E_R w_0&\ge\alpha/2, \label{scalar:Rmass}\\
 \E_R\bigl(\one_{\{|A|<u/2\}}+|A-A'|^2\bigr)
     &\le12\alpha^{-1}\bigl((76e/u^2)^2+81e^2\bigr)
          =:E_0, \label{scalar:Rerror}\\
 \E_{X_0\times Y_0}Z&\le24e/\alpha. \label{scalar:RZ}
\end{align}
Here and below norms and averages with a set as subscript use its
normalized counting measure.

On \(R\), let \(\psi=A/|A|\) and \(\psi'=A'/|A'|\), assigning the
value one at zeros.  Every \(h\in H\) preserves \(R\), and the
zero set of \(A\) is invariant.  Normalization changes the distance
between \(A,A'\) by at most \(4/u\) where \(|A|\ge u/2\).
Thus, for every \(h\in H\),
\begin{equation}\label{scalar:psierrors}
 \norm{\psi-\psi'}_{2,R}\le(2+4/u)\sqrt{E_0}\le t,\qquad
 \norm{\Delta_h\psi-\square\rho_h}_{2,R}
                         \le2\sqrt{E_0}\le t.
\end{equation}
These numerical bounds follow, for example, from
\(E_0\le2^{29}e^2\alpha^{-5}\) and
\eqref{scalar:parameters}.

\subsection{Removing the dependence on four vertices}

We next factor \(\psi\), up to a small error and an invariant factor,
into one phase on each edge.  This step is the reason for the second
application of the Fourier lemma.

Write \(y=(b_0,b_1)\), and introduce independent
\(a'_0\in X_0,a'_1\in X_1\).  For a phase \(P\) on \(R\), put
\[
 \mathcal R_aP=
 \frac{P(a_0,a_1,y)P(a'_0,a'_1,y)}
      {P(a_0,a'_1,y)P(a'_0,a_1,y)}.
\]
Define \(\mathcal R_b\) similarly, using independent
\(b'_0\in Y_0,b'_1\in Y_1\).
If \(P\) is a product of a function of \(a_0\) and a function of
\(a_1\), with \(y\) fixed, then \(\mathcal R_aP=1\).
In particular,
\[
                \mathcal R_a(\square\rho_h)
                  =\mathcal R_b(\square\rho_h)=1.
\]

Let simultaneous translation now act on all six arguments of a
quotient.  By \eqref{scalar:psierrors} and telescoping,
\[
 \norm{\Delta_h(\mathcal R_a\psi)-1}_2\le4t,\qquad
 \norm{\mathcal R_a\psi-\mathcal R_a\psi'}_2\le4t.
\]
Averaging the first estimate over \(h\in H\), then using the second,
gives
\[
              \norm{\mathcal R_a\psi-
                       \mathcal I_H(\mathcal R_a\psi')}_2\le8t.
\]
The same statements hold for \(\mathcal R_b\).
Each of the six arguments of either quotient of \(\psi'\) has at
most \(S\) labels.
Apply Lemma~\ref{scalar:fourier} to the two quotients at precision
\(t\), and round the resulting functions to the nearest point of
\(\T\).  Rounding at most doubles their distance to any phase.
We obtain phases \(\Theta_a,\Theta_b\) such that
\begin{equation}\label{scalar:quotientapprox}
       \norm{\mathcal R_a\psi-\Theta_a}_2\le18t,\qquad
       \norm{\mathcal R_b\psi-\Theta_b}_2\le18t.
\end{equation}
Each is constant on products of cosets of a subspace of \(H\),
of codimension at most \(72t^{-2}\log(2S)\).
Intersect the two subspaces and call the result \(H'\).  Then
\[
                        [G:H']\le p^J.
\]
In particular, changing even one argument of \(\Theta_a\) or \(\Theta_b\) by
an element of \(H'\) leaves its value unchanged.

We now fix \(a'_0,a'_1,b'_0,b'_1\).  The elementary identities
underlying the factorization are worth recording.  Set
\[
 L_0(y)=\psi(a_0,a'_1,y),\quad
 L_1(y)=\psi(a'_0,a_1,y),\quad
 L_*(y)=\psi(a'_0,a'_1,y),
\]
and, for any of these three functions, set
\[
                 (\mathcal PL)(y)=
                   \frac{L(b_0,b'_1)L(b'_0,b_1)}
                        {L(b'_0,b'_1)}.
\]
Then \(\psi=(\mathcal R_a\psi)L_0L_1/L_*\) and
\(L=(\mathcal R_bL)(\mathcal PL)\).  Combining them gives
\begin{equation}\label{scalar:exactfactor}
 \psi=(\mathcal R_a\psi)
           \frac{(\mathcal R_bL_0)(\mathcal R_bL_1)}
                {\mathcal R_bL_*}
           \frac{(\mathcal PL_0)(\mathcal PL_1)}
                {\mathcal PL_*}.
\end{equation}
The first four quotients are approximated by \(\Theta_a\) and three
evaluations of \(\Theta_b\).  The final fraction consists of nine
evaluations of \(\psi\).

Choose all four fixed points together.  Before fixing, each of the
four quotient errors has squared mean at most \((18t)^2\), and
each of the nine evaluations of \(\psi-\psi'\) has squared mean at
most \(t^2\).  The expected sum of these thirteen squared errors,
averaged over whichever vertices remain free, is at most
\[
                       4(18t)^2+9t^2<(50t)^2.
\]
Some choice of the fixed points has this bound.  For that choice,
each individual error has \(L^2\) norm at most \(50t\).

Replace the first four quotients in \eqref{scalar:exactfactor} by
their approximants and call their product \(\Theta_*\).
It is invariant under simultaneous \(H'\)-translation of the four
free vertices.  The last fraction is a product of four edge phases.
One explicit choice is
\begin{align*}
 d_{00}(a_0,b_0)
    &=\psi(a_0,a'_1,b_0,b'_1),\\
 d_{01}(a_0,b_1)
    &=\frac{\psi(a_0,a'_1,b'_0,b_1)}
            {\psi(a_0,a'_1,b'_0,b'_1)},\\
 d_{10}(a_1,b_0)
    &=\frac{\psi(a'_0,a_1,b_0,b'_1)}
            {\psi(a'_0,a'_1,b_0,b'_1)},\\
 d_{11}(a_1,b_1)
    &=\frac{\psi(a'_0,a_1,b'_0,b_1)
             \psi(a'_0,a'_1,b'_0,b'_1)}
            {\psi(a'_0,a_1,b'_0,b'_1)
             \psi(a'_0,a'_1,b'_0,b_1)}.
\end{align*}
It follows that
\begin{equation}\label{scalar:edgefactor}
       \norm{\psi-\Theta_*\prod_{i,j}d_{ij}}_{2,R}\le200t.
\end{equation}
Moreover
\[
             \widetilde d_{00}(a_0,b_0)
                    =\psi'(a_0,a'_1,b_0,b'_1)
\]
is an \(S\)-step phase on \(X_0\times Y_0\), and
\begin{equation}\label{scalar:edgeapprox}
       \norm{d_{00}-\widetilde d_{00}}_{2,X_0\times Y_0}\le50t.
\end{equation}

\subsection{A corrected phase with cube average close to one}

For \(i,j\in\{0,1\}\), put
\[
                g_{ij}(a_i,b_j)
                     =\frac{\mathcal C^{\,i+j}\phi(a_i,b_j)}
                            {d_{ij}(a_i,b_j)},
\]
where \(\mathcal C\) denotes complex conjugation.
Then \(\prod_{i,j}g_{ij}=\Xi/\prod_{i,j}d_{ij}\).
For \(h\in H'\), the invariant factor \(\Theta_*\) disappears under
\(\Delta_h\).  Equations \eqref{scalar:psierrors} and
\eqref{scalar:edgefactor}, applied at a point and its translate,
therefore give
\begin{equation}\label{scalar:mixedcube}
                  \norm{\prod_{i,j}\Delta_hg_{ij}-1}_{2,R}
                                      \le401t.
\end{equation}
Indeed, \(\Delta_h\Xi=\square\rho_h\), and the left side is
the distance between \(\Delta_h\Xi\) and
\(\Delta_h\prod d_{ij}\), after division by a phase.

The real part of the mixed rectangle average in
\eqref{scalar:mixedcube} is at least \(1-401t\).
Apply the mixed rectangle Cauchy--Schwarz inequality, conjugating
the inputs at corners \(01,10\) so that their rectangular product
is the product displayed there.  All four rectangle norms are at
most one.  Consequently
\[
                  \norm{\Delta_hg_{00}}_{\square(X_0,Y_0)}
                                      \ge1-401t.
\]

We also need the two rectangular increments to lie in \(H'\).
Partition \(X_0\) and \(Y_0\) into \(H'\)-cosets.
For any function \(F\) on \(X_0\times Y_0\), condition its rectangle
average on the cosets \(P_0,P_1,Q_0,Q_1\) of its four vertices.
Mixed rectangle Cauchy--Schwarz and the arithmetic--geometric mean
inequality give the bound
\[
 \prod_{i,j}\norm F_{\square(P_i,Q_j)}
             \le\frac14\sum_{i,j}\norm F_{\square(P_i,Q_j)}^4.
\]
Averaging over the cosets therefore yields
\[
 \norm F_{\square(X_0,Y_0)}^4
       \le \E_{C'}\norm F_{\square(C')}^4,
\]
where \(C'\) is a uniformly chosen product of two \(H'\)-cosets
inside \(X_0\times Y_0\).
Apply this with \(F=\Delta_hg_{00}\), then average over \(h\in H'\).
The rectangle identity on each \(C'\) gives
\begin{equation}\label{scalar:nearmean}
                    \E_{C'}D_{C'}(g_{00})^8
                        \ge(1-401t)^4\ge1-1604t.
\end{equation}
Here \(D_{C'}\) uses increments in \(H'\) and normalized measure on
\(C'\).

By \eqref{scalar:Rmass}, the products with
\(\E_{C'}w_0\ge\alpha/4\) constitute at least an \(\alpha/4\)
fraction.  The average over all products of
\[
              1-D_{C'}(g_{00})^8+
                   \norm{d_{00}-\widetilde d_{00}}_{2,C'}^2
\]
is at most \(1604t+(50t)^2\le1605t\).
The average of \(\E_{C'}Z\) is at most \(24e/\alpha\), by
\eqref{scalar:RZ}.  Passing to the products with the required
\(w_0\)-mass and applying Markov's inequality with factor three to
each quantity supplies one product
\[
                       C'=(a_*+H')\times(b_*+H')
\]
for which
\begin{align}
 \E_{C'}w_0&\ge\alpha/4,&
 \E_{C'}Z&\le300e/\alpha^2,\label{scalar:selectedmass}\\
 1-D_{C'}(g_{00})^8+
           \norm{d_{00}-\widetilde d_{00}}_{2,C'}^2
      &\le2\cdot10^4t/\alpha. \label{scalar:selectederror}
\end{align}

Corollary~\ref{near:cosets} now gives a test phase \(s_0\) on \(C'\)
with
\[
       \norm{g_{00}-s_0}_{2,C'}^2
                         \le8192\cdot2\cdot10^4t/\alpha.
\]
Its bilinear form and one-variable factors extend to a test on
\(G^2\), as described in that corollary.
Put
\[
                         v_0=\one_{C'}\widetilde d_{00}s_0.
\]
It has modulus at most one, is supported on \(C'\), and has a test
expansion of cost at most \(S\).
Since \(\phi=d_{00}g_{00}\) on \(X_0\times Y_0\),
\begin{equation}\label{scalar:localapprox}
                            \norm{\phi-v_0}_{2,C'}^2
                                      \le10^9t/\alpha.
\end{equation}
The estimate follows by changing the two factors and using
\eqref{scalar:selectederror}; the chosen constant bounds
\(2\cdot8192\cdot2\cdot10^4+4\cdot10^4\).

\subsection{Transport along diagonals and iteration}

Write \(q=|H'|/|G|\), so \(q\ge p^{-J}\).
The simultaneous translates of \(C'\) fill
\[
                  V=\{(a,b):a-b\in a_*-b_*+H'\},
\]
which has density \(q\) in \(G^2\).
For \(z=(a,b)\in V\), exactly the shifts
\(h\in a_*-a+H'\) take \(z\) into \(C'\).  Their proportion is
\(q\).  No shift takes a point outside \(V\) into \(C'\).
Define on all of \(G^2\)
\begin{equation}\label{scalar:transport}
                     v_1(z)=q^{-1}\E_h g_h(z)v_0(T_hz).
\end{equation}
On \(V\), this is an ordinary average over the shifts taking \(z\)
into \(C'\); off \(V\), it is zero.  In particular \(|v_1|\le1\).
Translation preserves test cost, and multiplication by \(g_h\)
has cost at most \(K_e\).  Hence \eqref{scalar:transport} has a
test expansion of cost at most
\[
                              q^{-1}K_eS.
\]

To estimate the error, choose \(z\) uniformly in \(V\), and then
choose \(h\) uniformly among the shifts taking \(z\) into \(C'\).
Under the change of variables \(z'=T_hz\), this is the uniform
product law on \(C'\times G\).  Indeed the inverse is
\((z',h)\mapsto(T_{-h}z',h)\), and all admissible pairs have equal
weight.  For each pair, the identity \(\phi=\rho_hT_h\phi\) gives
\[
 \phi(z)-g_h(z)v_0(z')
     =\rho_h(z)\bigl(\phi(z')-v_0(z')\bigr)
          +\bigl(\rho_h(z)-g_h(z)\bigr)v_0(z').
\]
Jensen's inequality, \eqref{scalar:localapprox}, and
\eqref{scalar:selectedmass} therefore give
\begin{equation}\label{scalar:transporterror}
 \norm{\phi-v_1}_{2,V}^2
       \le2\norm{\phi-v_0}_{2,C'}^2+2\E_{C'}Z
       \le2\cdot10^9t/\alpha+600e/\alpha^2.
\end{equation}
The difference \(a-b\) is uniform on \(a_*-b_*+H'\) for uniform
points of either \(V\) or \(C'\).  Thus
\begin{equation}\label{scalar:removedmass}
                            \E_V|m'|^2=\E_{C'}w_0\ge\alpha/4.
\end{equation}

Start with \(m'=m\).  At each step for which
\(\norm{\omega m'}_2\ge s/2\), carry out the construction above,
insert the term \(m'v_1\), and replace \(m'\) by \(m'\one_{V^c}\).
The inserted terms have disjoint supports: a later weight vanishes
on every previously removed diagonal.
Multiplication by \(m'(d)\) does not increase their test costs.

By \eqref{scalar:removedmass}, the squared \(L^2\) norm of the
remaining weight decreases by at least \(q\alpha/4\) at a step.
It is initially at most one.  The sum of the densities \(q\) of
all chosen sets is therefore at most \(4/\alpha\), and, since
each \(q\ge p^{-J}\), the number of steps is at most
\(4p^J/\alpha\).
In particular the procedure terminates, with a final weight
satisfying \(\norm{\omega m'}_2<s/2\).

Let \(v\) be the sum of the inserted terms.  It is one-bounded.
On the removed diagonals the squared errors add, and
\eqref{scalar:transporterror} bounds their total by
\[
 \frac4\alpha\left(\frac{2\cdot10^9t}{\alpha}
                              +\frac{600e}{\alpha^2}\right)
                              \le s^2/16.
\]
For the final inequality, use
\(t\le2^{-200}\alpha^8\), \(e\le t\), and
\(\alpha\le s^8/8^4\).  Thus \(cv\) approximates \(cm\phi\) on
the removed diagonals with \(L^2\) error at most \(s/4\).
On the remaining diagonals \(v=0\), and the error is at most
\[
                       \norm{cm'\phi}_2
                              \le\norm{\omega m'}_2<s/2.
\]
Finally replace \(c\) in \(cv\) by \(c_{s/4}\).  This costs at
most another \(s/4\), because \(|v|\le1\).
The total error is at most \(s\).

Each step has cost at most \(p^JK_eS\), there are at most
\(4p^J/\alpha\) steps, and multiplication by \(c_{s/4}\) costs
at most \(K_s\).  This proves \eqref{scalar:cost}.
Also \(Q\le2e^{-2}\) and
\[
 \log(2S)\le2Q\log(2K_e)\le4e^{-2}\log(2K_e),
 \qquad t^{-2}\le e^{-2}.
\]
These estimates give \(J\le10^3e^{-4}\log(2K_e)\).
Taking logarithms in \eqref{scalar:cost}, using \(p\ge3\), and
absorbing \(\log(\alpha^{-1})\) into \(Ce^{-4}\), gives
\eqref{scalar:logcost} and completes the proof of
Proposition~\ref{scalar:approximation}.

\section{Proof of the inverse theorem}\label{completion:section}

We now assemble the constructions and choose their parameters.
The order of this choice is useful: every accuracy required of the
initial coordinates can be determined from \(\delta\) alone,
before those coordinates or their partitions are constructed.

\subsection{Choosing the accuracy before the coordinates}

Assume \(\beta(f)\ge\delta\), and set
\begin{equation}\label{completion:first-parameters}
 r=\lceil8/\delta\rceil,\qquad \lambda_-=\delta/8,\qquad
 s=\frac{\lambda_-\delta}{100r},\qquad
 \eta=s^2,\qquad q_0=\eta/2.
\end{equation}
For the matrix detector and the spectral gap, take
\begin{align}
 \kappa&=\left(\frac{\lambda_-^3q_0}{2r}\right)^4,&
 \varepsilon&=\frac{\kappa^2}{2^{20}(r+1)^3},&
 \nu&=\frac{\kappa^2}{2^{20}(r+1)^{15}},
                  \label{completion:matrix-parameters}\\
 m_{\max}&=\left\lceil8r^2\nu^{-4}\right\rceil+1,&
 \gamma&=\frac{\eta\nu^2}{16m_{\max}^2r^2}.
                  \label{completion:gap-parameters}
\end{align}
For the scalar approximation, take
\begin{equation}\label{completion:scalar-parameters}
 \alpha_0=\left(\frac{\lambda_-^3s^2}{4}\right)^4,
 \qquad \alpha=\min\{\alpha_0,s^8/8^4\},
 \qquad e=(\alpha/2^{60})^{1024}.
\end{equation}
In particular, \(e\le s/4\). The eigenvector construction uses the
matrix accuracy
\begin{equation}\label{completion:basis-accuracy}
 a_0=\left(10^{62}(r+1)^{36}(e/100)^{-10}\gamma^{-9}\right)^{-1}.
\end{equation}
Finally prescribe the accuracy of the initial coordinates to be
\begin{equation}\label{completion:zeta}
       \zeta=\min\{1/2,\ \varepsilon/32,\ e/100,\ a_0/16\}.
\end{equation}
Table~\ref{completion:table} summarizes the roles of these
parameters. All these choices precede the application of
Lemma~\ref{bundle:coordinates}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Parameter & Role & Where used\\
\midrule
\(r\), \(\lambda_-\) & dimension bound and spectral cutoff &
  Lemma~\ref{bundle:coordinates}\\
\(s\) & \(L^2\) accuracy for each scalar summand &
  Proposition~\ref{scalar:approximation}\\
\(\eta=s^2\), \(q_0=\eta/2\) & measure of discarded diagonals &
  Corollary~\ref{cor:field-gap}\\
\(\kappa,\varepsilon,\nu\) & detector parameters &
  Lemma~\ref{lem:detector}\\
\(m_{\max}\), \(\gamma\) & number of selected fields; spectral gap &
  Lemma~\ref{lem:selection}, Corollary~\ref{cor:field-gap}\\
\(\alpha_0,\alpha,e\) & robustness and accuracy for scalar phases &
  Proposition~\ref{scalar:approximation}\\
\(a_0\) & matrix accuracy for the eigenvectors &
  Proposition~\ref{eigen:scalarization}\\
\(\zeta\) & accuracy of the initial coordinates &
  Lemma~\ref{bundle:coordinates}\\
\bottomrule
\end{tabular}
\caption{The parameters of Section~\ref{completion:section}. Each
reciprocal is at most \((C/\delta)^C\).}
\label{completion:table}
\end{table} Every reciprocal in
\eqref{completion:first-parameters}--\eqref{completion:zeta},
as well as \(r\) and \(m_{\max}\), is bounded by
\((C/\delta)^C\). This follows simply by substituting the displayed
formulas: there are a fixed number of products, minima, and fixed
powers, and \(r\le9/\delta\).

Apply Lemma~\ref{bundle:coordinates} at this \(\zeta\).
It produces the exact data with some
\(\lambda\in[\lambda_-,\delta/4]\) and
\begin{equation}\label{completion:logL}
                         \log L\le(C/\delta)^C.
\end{equation}
The value of \(\kappa\) chosen above is admissible in
Lemma~\ref{lem:detector}, because \(\lambda\ge\lambda_-\).
The condition \(\zeta\le\varepsilon/32\) permits its tensor
approximation. Lemma~\ref{lem:selection} gives a list of at most
\(m_{\max}\) tests. Corollary~\ref{cor:field-gap} then gives
the field \(A_*\) with
\[
                        \Prob(\mingap A_*\le\gamma)<\eta.
\]
Indeed its stated gap, using the actual list length \(m\), is at
least the \(\gamma\) in \eqref{completion:gap-parameters}.

The partition size \(K\) in the detector satisfies
\(\log K\le C\varepsilon^{-2}\log(2L)\le(C/\delta)^C\).
Equation~\eqref{eq:A-complexity} applies at \(a_0\), since
\(a_0\ge16\zeta\), and gives
\[
                         \log L_A(a_0)\le(C/\delta)^C.
\]
The construction of Section~\ref{eigen:section}, at scalar accuracy
\(e\), therefore gives an invariant set \(E\), with
\(\Prob(E^c)<\eta\), and a factorization
\begin{equation}\label{completion:diagonalization}
            \Phi(z)=U(z)\diag(\phi_1(z),\ldots,\phi_r(z))W(d)
                         \qquad (z\in E).
\end{equation}
It also gives one-bounded step approximations to
\[
       c_j=\one_E\lambda\ell U_j,
       \qquad \rho_{j,h}=\phi_j\,\overline{T_h\phi_j},
\]
with \(L^2\) errors at most \(e\), averaged in \(h\) for the
increments, and a common class bound \(K_*\ge2\) satisfying
\begin{equation}\label{completion:scalar-complexity}
                            \log K_*\le(C/\delta)^C.
\end{equation}
The same coefficient approximation is accurate to \(s/4\),
because \(e\le s/4\). This verifies all approximation requirements
of Proposition~\ref{scalar:approximation} using only the one
prescribed initial accuracy.

\subsection{The scalar hypotheses and the total cost}

Put
\[
                     m_j(d)=(W(d)u_0(d))_j.
\]
Since \(W\) is unitary and \(\norm{u_0}\le1\), each
\(m_j\) is one-bounded. Equation~\eqref{completion:diagonalization}
gives
\begin{equation}\label{completion:sum}
          \one_E\lambda\ell u
                   =\sum_{j=1}^r c_j(z)m_j(d)\phi_j(z).
\end{equation}

The eigenvectors need not lie in the active coordinate space.
Their active components supply the appropriate envelopes. Define
\[
                    \omega_j(d)=\one_E\norm{P(d)U_j(z)}.
\]
This is a well-defined function of \(d\). On \(E\), simultaneous
translation multiplies \(U_j\) by the cocycle and a scalar phase;
the cocycle commutes with \(P(d)\). Thus the displayed norm is
constant along each diagonal. Moreover
\(0\le\omega_j\le1\) and \(|c_j|\le\omega_j\), since
\(\ell=\ell P\) and \(\norm{\lambda\ell}\le1\).

For every one-bounded function \(v(d)\), the column
\[
                    F(z)=\one_E v(d)P(d)U_j(z)\phi_j(z)
\]
is active, has norm at most one, and satisfies
\(F(T_hz)=\sigma_h(z)F(z)\). On \(E\) this follows from the
factorization; off \(E\) both sides are zero, because \(E\) is
invariant. Lemma~\ref{bundle:nondegeneracy} yields
\begin{equation}\label{completion:robust}
                 D(c_jv\phi_j)^2
                       \ge\lambda^3\norm{\omega_jv}_2^2.
\end{equation}
In particular, if \(v\) is any restriction of \(m_j\) to a set
of diagonals and \(\norm{\omega_jv}_2\ge s/2\), then
\[
                D(c_jv\phi_j)^8
                   \ge(\lambda^3s^2/4)^4\ge\alpha_0.
\]
This is exactly the robust nondegeneracy hypothesis of
Proposition~\ref{scalar:approximation}.

Apply that proposition to each summand of
\eqref{completion:sum}, with \(K_e=K_s=K_*\). Each summand has
an approximation of \(L^2\) error at most \(s\) by a finite
linear combination of tests, of total absolute coefficient at most
\begin{equation}\label{completion:cost}
 J_* = 4K_*^2\alpha^{-1}p^{2J}S,
 \qquad S=K_*^{2\lceil e^{-2}\rceil},
 \qquad J\le10^3e^{-4}\log(2K_*).
\end{equation}
Every quantity in this expression has already been bounded. Since
\(p\ge3\), equations \eqref{completion:scalar-parameters} and
\eqref{completion:scalar-complexity} imply
\begin{equation}\label{completion:logcost}
                           \log_p J_*\le(C/\delta)^C.
\end{equation}
In particular, the appearance of large partitions creates just
one exponential: their logarithms are polynomial, and their powers
in \eqref{completion:cost} are also polynomial.

\subsection{Recovering the correlation}

Let \(\mathcal S\) be the sum of the \(r\) approximations just obtained.
Its coefficient cost is at most \(rJ_*\). Using
\(\norm{\lambda\ell u}_\infty\le1\),
\(\Prob(E^c)<\eta\), and the \(L^2\) bounds for the individual
summands, we have
\[
                  \norm{\lambda\ell u-\mathcal S}_1\le\eta+rs
                        \le2rs=\lambda_-\delta/50
                        \le\lambda\delta/4.
\]
Here \(\eta=s^2\le rs\). The initial correlation
\eqref{bundle:correlation}, multiplied by \(\lambda\), now gives
\[
                   \re\E\overline f\,\mathcal S\ge\lambda\delta/2.
\]
Every test in the expansion has absolute correlation with
\(\overline f\) at most \(\tau(f)\), since the class is closed
under conjugation. Therefore
\[
                      \tau(f)\ge\frac{\lambda\delta}{2rJ_*}.
\]
Equation~\eqref{completion:logcost} absorbs the polynomial
prefactor and proves
\(\tau(f)\ge p^{-(C/\delta)^C}\).
Returning from \((a,b)\) to \((x,y)\) gives the stated test in
the original coordinates. The phase and alternating-form reductions
in the introduction complete Theorem~\ref{thm:main}.
\qed

\begin{remark}[Where the quantitative bound is determined]
The three estimates in Section~\ref{separation:section} keep the
matrix stage polynomial: the detector loses only powers of the
matrix dimension, the covariance potential selects polynomially
many fields, and the small-gap bound is linear in the requested gap
threshold. All subsequent accuracies are fixed powers of these
parameters. The scalar Fourier argument contributes a subspace of
polynomial codimension, and hence a factor \(p\) to a polynomial
power. These are the only ingredients needed for the
single-exponential form of the final answer.
\end{remark}

\appendix

\section{Stability when the cube average is near one}\label{near:section}

This section identifies the functions that almost attain equality in
the directional cube average. We work first in the coordinates
\((x,y)\), with directions \((h,0)\), \((0,k)\), and \((t,-t)\).
All averages and \(L^2\) norms are normalized.

\begin{theorem}[Near equality]\label{near:stability}
Let \(G=\F_p^n\), where \(p\) is odd, and let \(f:G^2\to\C\) be
one-bounded. There are phases \(u,v,w:G\to\T\) and a bilinear form
\(B:G\times G\to\F_p\) such that the phase
\[
                   s(x,y)=u(x)v(y)w(x+y)\ep(B(x,y))
\]
satisfies
\begin{equation}\label{near:correlation}
          \operatorname{Re}\E_{x,y}f(x,y)\overline{s(x,y)}
                    \ge 1-4096(1-\beta(f)).
\end{equation}
Consequently
\[
           \tau(f)\ge1-4096(1-\beta(f)),\qquad
           \norm{f-s}_2^2\le8192(1-\beta(f)).
\]
\end{theorem}

The relevant algebraic identity is the scalar two-cocycle equation
\begin{equation}\label{near:cocycle}
       F(a,b)F(a+b,c)=F(b,c)F(a,b+c).
\end{equation}
For example, both a bilinear phase and a function
\(v(a+b)/(v(a)v(b))\) satisfy this equation.
If \(s\) is a test phase and \(X,Y\) are fixed, its normalized rectangle
\[
       \frac{s(X+a,Y+b)s(X,Y)}
            {s(X+a,Y)s(X,Y+b)}
\]
is a product of precisely these two kinds of cocycle.
The proof will first obtain an approximate cocycle from a nearly
extremal function, then correct it and read off its factors.

\subsection{Correcting an approximate scalar cocycle}

For any phase \(F:G^2\to\T\), define its multiplicative defect by
\[
  (\partial F)(a,b,c)
       =\frac{F(b,c)F(a,b+c)}{F(a+b,c)F(a,b)}.
\]
Thus \(\partial F=1\) is equivalent to \eqref{near:cocycle}.

\begin{lemma}[Cocycle correction]\label{near:repair}
Let \(G\) be a finite abelian group, and let \(F:G^2\to\T\). If
\[
           q^2=\E_{a,b,c}|1-\partial F(a,b,c)|^2,
                       \qquad q\le1/32,
\]
then there is an exact cocycle \(F_0:G^2\to\T\) with
\[
                         \norm{F-F_0}_2\le44q.
\]
\end{lemma}

\begin{proof}
\par\medskip\noindent\textbf{Weighted shifts.}\quad
Put \(N=|G|\). For matrices indexed by \(G\), use the normalized
Hilbert--Schmidt norm
\[
        \norm{A}_{\mathrm{nHS}}^2=N^{-1}\Tr(A^*A).
\]
Every unitary has norm one in this normalization, and multiplication
on either side by a unitary preserves the norm.
For each \(a\in G\), define a weighted translation by
\[
         (U_a v)(x)=F(x,a)v(x+a).
\]
This is a unitary operator on \(\C^G\). The two operators
\(U_aU_b\) and \(F(a,b)U_{a+b}\) have their only nonzero entry in row
\(x\) at column \(x+a+b\). The quotient of those entries is
\((\partial F(x,a,b))^{-1}\). Therefore
\begin{equation}\label{near:average-multiplication}
 \left(\E_{a,b}\norm{U_aU_b-F(a,b)U_{a+b}}_{\mathrm{nHS}}^2\right)^{1/2}
                    =q.
\end{equation}

\par\medskip\noindent\textbf{From an average defect to a uniform projective defect.}\quad
For unitaries \(A,B\), define
\[
              d(A,B)=\min_{\zeta\in\T}\norm{A-\zeta B}_{\mathrm{nHS}}.
\]
This is a metric after identifying scalar multiples. The triangle
inequality follows by multiplying the two optimizing phases, and
the metric is invariant under unitary multiplication on either side.
It measures how close two operators are when their scalar phases
may be adjusted.

For a fixed increment \(a\), the translated quotients
\[
                    L_a(t)=U_{a+t}U_t^{-1}
\]
give alternative candidates for \(U_a\). Inserting \(U_{t-s}\) on
the right of both factors in \(U_{a+s}U_s^{-1}\) gives
\[
 \begin{split}
 d(L_a(s),L_a(t))
 \le{}&d(U_{a+s}U_{t-s},U_{a+t})\\
      &+d(U_sU_{t-s},U_t).
 \end{split}
\]
When \(s,t\) are independent and uniform, each of
\((a+s,t-s)\) and \((s,t-s)\) is uniform on \(G^2\).
By \eqref{near:average-multiplication} and the \(L^2\) triangle
inequality,
\[
         \left(\E_{s,t}d(L_a(s),L_a(t))^2\right)^{1/2}\le2q.
\]
For each \(a\), choose \(s_a\) such that
\[
                \left(\E_t d(L_a(s_a),L_a(t))^2\right)^{1/2}\le2q.
\]
Choose the scalar multiple \(V_a\) of \(L_a(s_a)\) closest to \(U_a\).
For every \(t\),
\[
 \norm{V_a-U_a}_{\mathrm{nHS}}
       =d(V_a,U_a)
       \le d(V_a,L_a(t))+d(U_{a+t},U_aU_t).
\]
The first term has root mean square at most \(2q\) for each \(a\);
the second has root mean square at most \(q\) after averaging \(a,t\).
It follows that
\begin{equation}\label{near:close-VU}
           \left(\E_a\norm{V_a-U_a}_{\mathrm{nHS}}^2\right)^{1/2}
                       \le3q.
\end{equation}

For fixed \(a,b\), the translated quotients satisfy the exact identity
\[
                    L_a(b+t)L_b(t)=L_{a+b}(t).
\]
Compare its three terms to \(V_a,V_b,V_{a+b}\) in the metric \(d\),
and average over \(t\). Each replacement has mean at most \(2q\).
Thus
\[
                       d(V_aV_b,V_{a+b})\le6q
                       \qquad\text{for every }a,b.
\]
Choose an optimizing scalar \(\lambda(a,b)\in\T\). Then
\begin{equation}\label{near:uniform-multiplication}
          \norm{V_aV_b-\lambda(a,b)V_{a+b}}_{\mathrm{nHS}}\le6q
                       \qquad\text{for every }a,b.
\end{equation}
The phases \(\lambda\) remain close to the original \(F\):
\begin{equation}\label{near:lambda-F}
                           \norm{\lambda-F}_2\le16q.
\end{equation}
To see this, compare \(\lambda(a,b)V_{a+b}\) to \(F(a,b)V_{a+b}\)
through \(V_aV_b\), \(U_aU_b\), and \(F(a,b)U_{a+b}\).
The four successive errors have root mean square at most
\(6q\), \(6q\), \(q\), and \(3q\), respectively, by
\eqref{near:average-multiplication},
\eqref{near:close-VU}, and \eqref{near:uniform-multiplication}.
The distance between the first and last terms is
\(|\lambda(a,b)-F(a,b)|\), proving \eqref{near:lambda-F}.

\par\medskip\noindent\textbf{Correcting the remaining scalar defect.}\quad
Compute \(V_aV_bV_c\) using either order of multiplication.
Two applications of \eqref{near:uniform-multiplication} in each
order show that
\[
                    |1-\partial\lambda(a,b,c)|\le24q\le3/4
                    \qquad\text{for every }a,b,c.
\]
Let \(r(a,b,c)\in(-\pi,\pi]\) be the argument of
\(\partial\lambda(a,b,c)\). For \(0\le u\le3/4\),
\[
                 2\arcsin(u/2)\le7u/6;
\]
for instance, the derivative of the left side is at most
\(8/\sqrt{55}<7/6\) on that interval.
Consequently
\begin{equation}\label{near:r-bound}
                               \norm{r}_\infty\le28q.
\end{equation}

The cancellation identity \(\partial^2\lambda=1\) means that
\[
 \begin{split}
 R(a,b,c,t)={}&r(b,c,t)-r(a+b,c,t)+r(a,b+c,t)\\
             &-r(a,b,c+t)+r(a,b,c)
 \end{split}
\]
is an integer multiple of \(2\pi\). This can also be checked directly
by substituting \(e^{ir}=\partial\lambda\): every factor of
\(\lambda\) cancels.
But \(|R|\le140q<2\pi\), so \(R=0\).
Define the real two-variable function
\[
                       w(a,b)=-\E_t r(a,b,t).
\]
Averaging the identity \(R=0\) in \(t\), and using that \(c+t\) is
uniform, gives
\[
             r(a,b,c)=w(b,c)-w(a+b,c)+w(a,b+c)-w(a,b).
\]
Hence
\[
                        F_0(a,b)=\lambda(a,b)e^{-iw(a,b)}
\]
satisfies \(\partial F_0=1\).
By \eqref{near:r-bound}, \(\norm{F_0-\lambda}_2\le28q\).
Combining this with \eqref{near:lambda-F} gives
\[
 \norm{F-F_0}_2\le\norm{F-\lambda}_2+\norm{\lambda-F_0}_2
                            \le16q+28q=44q.\qedhere
\]
\end{proof}

\subsection{The form of an exact cocycle}

\begin{lemma}[Scalar cocycles on a vector space]\label{near:classification}
Let \(G=\F_p^n\), where \(p\) is odd. Every phase
\(F_0:G^2\to\T\) satisfying \eqref{near:cocycle} has the form
\begin{equation}\label{near:classified}
       F_0(a,b)=c\,\ep(B(a,b))\,\frac{v(a+b)}{v(a)v(b)},
\end{equation}
where \(c\in\T\), \(v:G\to\T\), and \(B:G\times G\to\F_p\)
is bilinear. The form \(B\) may be chosen alternating.
\end{lemma}

\begin{proof}
Taking the middle argument to be zero in the cocycle identity gives
\(F_0(a,0)=F_0(0,b)=c\), independent of \(a,b\).
Put \(\sigma=F_0/c\), so that
\(\sigma(a,0)=\sigma(0,a)=1\).
On \(\T\times G\), define
\[
                   (z,a)(w,b)=(zw\sigma(a,b),a+b).
\]
Associativity is precisely the cocycle equation.
The identity is \((1,0)\), and the inverse of \((z,a)\) is
\[
                  \bigl(z^{-1}\sigma(a,-a)^{-1},-a\bigr).
\]
This is both a left and a right inverse because the cocycle equation
at \((a,-a,a)\) gives \(\sigma(a,-a)=\sigma(-a,a)\).
Thus we have a group whose elements \((z,0)\) are central.

Set
\[
                        \kappa(a,b)=\frac{\sigma(a,b)}{\sigma(b,a)}.
\]
If \(P,Q\) have second coordinates \(a,b\), then
\[
                        PQ=(\kappa(a,b),0)QP.
\]
For a third element of second coordinate \(c\), move it past \(Q\)
and then past \(P\). Since the scalar factors are central, comparison
with moving it past \(PQ\) at once gives
\[
                  \kappa(a+b,c)=\kappa(a,c)\kappa(b,c).
\]
Also \(\kappa(b,a)=\kappa(a,b)^{-1}\), so the same multiplicativity
holds in the second variable.
Since \(pa=0\), every \(\kappa(a,b)\) is a \(p\)-th root of unity.
We may therefore write
\[
                          \kappa(a,b)=\ep(A(a,b)),
\]
where \(A\) is additive in both variables, hence bilinear over
\(\F_p\). The equality \(\kappa(a,a)=1\) makes \(A\) alternating.

Because \(p\) is odd, \(B=A/2\) is defined, and the bilinear phase
\(\ep(B(a,b))\) has alternating quotient \(\kappa(a,b)\).
Dividing \(\sigma\) by this phase gives a symmetric normalized
cocycle \(\sigma_1\).
Repeat the group construction with \(\sigma_1\). The resulting group
is abelian.

Choose a basis \(e_1,\ldots,e_n\) of \(G\).
The \(p\)-th power of \((1,e_i)\) is \((z_i,0)\) for some \(z_i\in\T\).
Choose \(u_i\in\T\) with \(u_i^p=z_i^{-1}\).
Then \((u_i,e_i)^p=(1,0)\).
The adjusted lifts commute, so their products define a homomorphism
from \(G\) to this group, of the form
\[
                              a\longmapsto(v(a),a).
\]
The exponents of the basis lifts can be read modulo \(p\), so this
map is well-defined. Its homomorphism property says
\[
                     v(a)v(b)\sigma_1(a,b)=v(a+b).
\]
Restoring \(\ep(B)\) and \(c\) gives \eqref{near:classified}.
\end{proof}

\subsection{From a near-extremal cube to an approximate cocycle}

\begin{proof}[Proof of Theorem~\ref{near:stability}]
Put \(\epsilon=1-\beta(f)\).
If \(\epsilon\ge1/4096\), choose a constant phase \(s\) for which
\(\operatorname{Re}\E f\overline{s}\ge0\); this already proves
\eqref{near:correlation}. We may therefore assume
\(\epsilon<1/4096\).

Write \(f=|f|g\), where \(g\) is a phase everywhere, assigning any
phase at a zero of \(f\). On a random directional cube, let \(C\)
be the alternating product of the eight values of \(g\), and let
\(m\) be the product of the eight corresponding values of \(|f|\).
The cube product of \(f\) is \(mC\). Since \(0\le m\le1\) and
\(\operatorname{Re}C\le1\),
\[
 \E(1-|f|)\le \E(1-m)\le\epsilon,\qquad
 \E(1-\operatorname{Re}C)\le
       \E(1-\operatorname{Re}(mC))+\E(1-m)\le2\epsilon.
\]
For each choice of \(X,Y\), form
\[
              F(a,b)=
       \frac{g(X+a,Y+b)g(X,Y)}{g(X+a,Y)g(X,Y+b)}.
\]
Direct cancellation gives
\begin{equation}\label{near:cube-defect}
       \partial F(a,b,c)
          =\Delta_{(a,0)}\Delta_{(0,c)}
                       \Delta_{(b,-b)}g(X,Y+b).
\end{equation}
Indeed, the four factors in its numerator are the values at
\[
 (X,Y+b),\quad (X+a,Y+b+c),\quad
 (X+a+b,Y),\quad (X+b,Y+c),
\]
and the denominator contains the other four cube vertices.
When \(X,Y,a,b,c\) are uniform and independent, so are
\(X,Y+b,a,c,b\). Since \(|1-C|^2=2(1-\operatorname{Re}C)\),
averaging \eqref{near:cube-defect} over \(X,Y\) gives a choice of
those two points for which
\[
                 q^2:=\E_{a,b,c}|1-\partial F(a,b,c)|^2
                           \le4\epsilon,
                     \qquad q<1/32.
\]
By Lemma~\ref{near:repair}, there is an exact cocycle \(F_0\) with
\(\norm{F-F_0}_2\le44q\). Lemma~\ref{near:classification}
describes its factors.

Undo the rectangle normalization by defining
\[
 s(X+a,Y+b)=
          F_0(a,b)\frac{g(X+a,Y)g(X,Y+b)}{g(X,Y)}.
\]
All the normalizing factors are phases, so
\[
                       \norm{g-s}_2=\norm{F-F_0}_2\le44q.
\]
Moreover, \(s\) is a test phase. To check this explicitly,
substitute \eqref{near:classified}, put \(x=X+a,y=Y+b\), and note
that \(v(a+b)\) becomes a function of \(x+y\).
The bilinear term expands as
\[
 B(x-X,y-Y)=B(x,y)-B(x,Y)-B(X,y)+B(X,Y).
\]
The last three terms, and the axis values of \(g\), are absorbed
into the one-variable phases and a constant.

For two phases,
\(\operatorname{Re}\E g\overline{s}=1-\frac12\norm{g-s}_2^2\).
Consequently
\[
 \operatorname{Re}\E g\overline{s}
       \ge1-\tfrac12(44q)^2
       \ge1-3872\epsilon.
\]
Since \(\E|f-g|=\E(1-|f|)\le\epsilon\), we obtain
\[
                 \operatorname{Re}\E f\overline{s}
                           \ge1-3873\epsilon
                           \ge1-4096\epsilon.
\]
The class of test phases is closed under conjugation, giving the
asserted bound for \(\tau(f)\).
Finally,
\[
 \norm{f-s}_2^2
   =\E|f|^2+1-2\operatorname{Re}\E f\overline{s}
   \le2\bigl(1-\operatorname{Re}\E f\overline{s}\bigr)
   \le8192\epsilon.
\]
This argument also proves the last inequality in the previously
discarded case \(\epsilon\ge1/4096\).
\end{proof}

\begin{corollary}[Restriction to a product of cosets]\label{near:cosets}
Let \(H\le G\), and let
\[
                   C=(a_0+H)\times(b_0+H)
\]
be a product of cosets in the reflected coordinates.
For a one-bounded \(g:C\to\C\), let \(D_C(g)^8\) denote its cube
average with both base coordinates uniform on their cosets and
all three increments in \(H\), in the horizontal, vertical, and
simultaneous directions. There is a global test phase
\[
                      s(a,b)=u(a)v(b)w(a-b)\ep(B(a,b))
\]
such that
\[
                 \norm{g-s}_{2,C}^2\le8192\bigl(1-D_C(g)^8\bigr).
\]
\end{corollary}

\begin{proof}
Use the coordinates \(x=a-a_0\), \(y=b_0-b\) on \(H^2\).
The simultaneous direction becomes \((h,-h)\), and the horizontal
and vertical directions remain the corresponding coordinate
directions, after an immaterial change of sign in a uniform increment.
Theorem~\ref{near:stability} on \(H\) gives the required approximation
there.

Extend its bilinear form to a form \(\widetilde B\) on \(G\times G\)
by completing a basis of \(H\) to a basis of \(G\).
Substituting \(x=a-a_0,y=b_0-b\) gives the global bilinear term
\(B(a,b)=-\widetilde B(a,b)\), together with one-variable phases
and a constant. The third factor is a function of \(a-b\) on
\(a_0-b_0+H\).
Extend the resulting three one-variable phases arbitrarily with
modulus one outside their respective cosets. This produces a global
test whose restriction has the stated error.
\end{proof}

\section{Choosing coordinates at a prescribed accuracy}\label{basis:section}

We prove the remaining approximation assertion in
Lemma~\ref{bundle:coordinates}.
Only one accuracy is prescribed. This permits a finite random
construction: take a moderate sample of projection columns, form
Gaussian linear combinations, and orthonormalize them wherever they
are well conditioned. The exceptional set is small enough that
arbitrary bases may be used there.

\begin{lemma}[Coordinates at a prescribed accuracy]\label{basis:coordinates}
For the kernels \(A_z\) in \eqref{bundle:kernel} and any
\(0<\zeta\le1/2\), one can choose
\(\lambda\in[\delta/8,\delta/4]\) and the bases of \(H_z\) so that
the row \(\ell\) and the unitaries \(\sigma_h\) in
\eqref{bundle:sigma} have the step approximations
\eqref{bundle:step-errors}. In fact the cocycle error can be at most
\(\zeta\) in \(L^2_z\) for each \(h\) separately.
\end{lemma}

\begin{proof}
We make the polynomial dependences explicit enough to keep track of
the number of exponentials. Put
\[
 B=1+8/\delta,\qquad
 V=10^6(r+1)(B+1)\zeta^{-1},\qquad
                   v=\frac{\delta^2V^{-12}}{1024}.
\]
All constants and powers used below are absolute. Their size is
immaterial; the point is that there are only polynomially many
scalar quantities to approximate, and only polynomial inverse
accuracies are required.

\subsection*{A cutoff avoiding the spectrum at one scale}

Average \(\lambda\) uniformly over \([\delta/8,\delta/4]\).
An eigenvalue lying within \(v\) of such a \(\lambda\) is greater
than \(\delta/16\); the trace bound permits at most \(16/\delta\)
such eigenvalues at any \(z\). Each eigenvalue excludes a set of
cutoffs of length at most \(2v\). Consequently
\[
 \E_\lambda\Prob_z
  \bigl(\operatorname{spec}(A_z)\cap[\lambda-v,\lambda+v]
                          \ne\varnothing\bigr)
       \le256v\delta^{-2}\le V^{-12}/4.
\]
Choose one \(\lambda\) for which the exceptional measure is at most
\(V^{-12}\). Let \(\chi\) vanish on \([0,\lambda-v]\), be linear
from zero to one on \([\lambda-v,\lambda+v]\), and equal one
thereafter. Outside this exceptional set,
\begin{equation}\label{basis:cutoff}
                         \chi(A_z)=P_z.
\end{equation}

\subsection*{A finite Gaussian choice of bases}

Recall \(c_j(z)=P_z(\,\cdot\,,j)\), the identities
\eqref{bundle:columns}, and the bound
\(\norm{c_j(z)}_2\le B\).
Take \(J=\lceil V^{10}\rceil\) independent uniform indices
\(k_1,\ldots,k_J\in G\). Independently take standard complex Gaussian
variables \(\gamma_{jl}\), \(1\le j\le J\), \(1\le l\le r\), with
density \(\pi^{-1}e^{-|w|^2}\) on \(\C\).
Set
\[
 \beta_{jl}=J^{-1/2}\gamma_{jl},\qquad
 w_l(z)=\sum_{j=1}^J\beta_{jl}c_{k_j}(z).
\]
Let \(W(z):\C^r\to H_z\) have columns \(w_l(z)\), and let \(W_0(z)\)
consist of the first \(m_z\) columns.

For a fixed \(z\), the empirical covariance satisfies
\[
 \E\left\|J^{-1}\sum_{j=1}^J
      c_{k_j}(z)c_{k_j}(z)^*-I_{H_z}\right\|_{\mathrm{HS}}^2
                  \le B^4/J.
\]
Here the Hilbert--Schmidt norm is computed on \(H_z\), with no
normalization by its dimension. This estimate is the variance identity for a sample
mean; each summand has Hilbert--Schmidt norm at most \(B^2\).
Except with probability at most \(4B^4/J\), the covariance is at least
\(\tfrac12I_{H_z}\).
Conditional on these indices, the columns of \(W_0(z)\) are independent
Gaussian vectors with that covariance.

Let \(a_*=V^{-10}\). If \(W_0(z)\) has least singular value less than
\(a_*\), there is a unit vector of coefficients whose image has norm
less than \(a_*\). One coefficient has magnitude at least \(r^{-1/2}\);
the corresponding column is within \(\sqrt r\,a_*\) of the span of
the other columns. Conditional on the other columns, its component in
a unit normal direction is a complex Gaussian of variance at least
\(1/2\). Its density is at most \(2/\pi\), so its probability of lying
in a disk of radius \(\sqrt r\,a_*\) is at most \(2ra_*^2\).
A union bound gives
\[
 \Prob\bigl(s_{\min}(W_0(z))<a_*\bigr)
       \le4B^4/J+2r^2a_*^2\le6V^{-6}.
\]
At rank zero there is no exceptional event.
Averaging in \(z\) and applying Markov shows that, with probability
at least \(1-6V^{-3}\), the set
\[
          \mathcal B=\{z:m_z>0,\ s_{\min}(W_0(z))<a_*\}
\]
has measure at most \(V^{-3}\).

Also \(\E|\gamma_{jl}|\le1\), so
\(\E\sum_j|\beta_{jl}|\le\sqrt J\).
With \(U=100r\sqrt J\), the probability that any column violates
\(\sum_j|\beta_{jl}|\le U\) is at most \(1/100\).
Fix one realization with both conclusions. We will use the crude
bound \(U\le V^7\).
Outside \(\mathcal B\), define the orthonormal basis by the polar
formula
\begin{equation}\label{basis:polar}
       \mathcal U_z=W_0(z)\bigl(W_0(z)^*W_0(z)\bigr)^{-1/2},
\end{equation}
and append zero columns through index \(r\).
On \(\mathcal B\), choose any orthonormal basis; at rank zero take
\(\mathcal U_z=0\). These are exact bases everywhere, so all covariance and
cocycle identities in Section~\ref{bundle:section} remain exact.

\subsection*{Recovering projection entries from a finite matrix}

Although \(P_z\) acts on \(L^2(G)\), we can approximate all its kernel
entries simultaneously using polynomially many entries of \(A_z\).
Define
\[
 \mathcal B_zg=\E_i\xi_{z,i}g(i),\qquad
 K_z=\mathcal B_z\mathcal B_z^*
                =\E_i\xi_{z,i}\xi_{z,i}^*.
\]
Then \(\mathcal B_z^*\mathcal B_z=A_z\).
Put
\[
 \psi(s)=\chi(s)/s,\qquad \phi(s)=\chi(s)/s^2
 \quad(0\le s\le1),
\]
with both functions zero near zero.
Since \(\lambda-v\ge\delta/16\), their suprema and Lipschitz constants
are at most
\[
                    L_0=10^4\delta^{-2}v^{-1}\le V^{20}.
\]
The singular-value decomposition gives
\(\chi(\mathcal B_z^*\mathcal B_z)
 =\mathcal B_z^*\psi(\mathcal B_z\mathcal B_z^*)\mathcal B_z\).
In kernel notation,
\begin{equation}\label{basis:kernel-functional}
            \chi(A_z)(i,j)
                   =\ip{\xi_{z,i}}{\psi(K_z)\xi_{z,j}}.
\end{equation}

We use an elementary Hilbert--Schmidt Lipschitz estimate:
if \(D,D'\) are self-adjoint and \(q\) is Lipschitz on their spectra,
then
\begin{equation}\label{basis:HS-Lipschitz}
             \norm{q(D)-q(D')}_{\mathrm{HS}}
                  \le\operatorname{Lip}(q)\norm{D-D'}_{\mathrm{HS}}.
\end{equation}
Indeed, in an eigenbasis of \(D\) on the left and an eigenbasis of
\(D'\) on the right, the corresponding entries are
\((q(s)-q(t))\ip{u}{v}\) and \((s-t)\ip{u}{v}\).
Squaring and summing proves the estimate.

Take \(M=\lceil L_0^2V^{260}\rceil\) independent uniform indices
\(n_1,\ldots,n_M\), and set
\[
                   K'_z=M^{-1}\sum_{\ell=1}^M
                             \xi_{z,n_\ell}\xi_{z,n_\ell}^*.
\]
Since \(\norm{\xi_{z,i}}\le1\), the expected squared
Hilbert--Schmidt error is at most \(1/M\).
Fix indices for which this is true after averaging over \(z\).
Outside a set of measure at most \(V^{-20}\),
\[
             \norm{K_z-K'_z}_{\mathrm{HS}}
                         \le V^{-120}/L_0.
\]
By \eqref{basis:HS-Lipschitz}, replacing \(K_z\) by \(K'_z\) in
\eqref{basis:kernel-functional} costs at most \(V^{-120}\),
simultaneously for all \(i,j\).

There is a finite formula for this replacement.
Let \(T:\C^M\to L^2(G^2)\) have columns \(\xi_{z,n_\ell}/\sqrt M\),
and put
\[
 D=T^*T=\bigl(A_z(n_\ell,n_{\ell'})/M\bigr)_{\ell,\ell'},
 \qquad
 a_i=T^*\xi_{z,i}
          =\bigl(A_z(n_\ell,i)/\sqrt M\bigr)_\ell.
\]
Then \(TT^*=K'_z\), \(\norm{a_i}\le1\), and another application of
the singular-value decomposition yields
\begin{equation}\label{basis:finite-projection}
              \ip{\xi_{z,i}}{\psi(K'_z)\xi_{z,j}}
                           =a_i^*\phi(D)a_j.
\end{equation}
Together with \eqref{basis:cutoff}, this approximates \(P_z(i,j)\)
to error \(V^{-120}\) off a set of measure at most
\(V^{-12}+V^{-20}\).

We record its dependence on the kernel entries.
If each required entry of \(A_z\) changes by at most \(\tau_0\) in
real and imaginary parts between two points, then \(D\) changes by
at most \(2\tau_0\) in Hilbert--Schmidt norm and each \(a_i\) by at
most \(2\tau_0\) in Euclidean norm.
Using \eqref{basis:HS-Lipschitz} for \(\phi\) and changing the three
factors in \eqref{basis:finite-projection}, its value changes by at
most \(6L_0\tau_0\).

\subsection*{Recovering the row and the change of coordinates}

Before orthonormalizing, the needed arrays are
\[
 t_z=\bigl(w_l(z)(0)\bigr)_{l=1}^r,\qquad
 G_z=W(z)^*W(z),\qquad
 C_{h,z}=W(T_hz)^*S_hW(z).
\]
Their entries are fixed linear combinations of, respectively,
\begin{equation}\label{basis:needed-entries}
       P_z(0,k_j),\qquad P_z(k_j,k_{j'}),\qquad
                                P_z(k_j+h,k_{j'}).
\end{equation}
For the last identity, note that
\(c_k(T_hz)=S_hc_{k+h}(z)\).
The sums of the absolute coefficients in these expressions are at
most \(U\), \(U^2\), and \(U^2\).
In particular
\[
       \norm{t_z}\le\sqrt r\,UB^2\le V^{10},
       \qquad \norm{C_{h,z}}_{\op}\le rU^2B^2\le V^{17}.
\]

On the complement of \(\mathcal B\), the nonzero eigenvalues of
\(G_z\) are at least \(a_*^2=V^{-20}\), because
\(WW^*\ge W_0W_0^*\ge a_*^2I_{H_z}\).
Thus sufficiently close Gram matrices at two such points have the
same rank. At their common rank \(m\), restrict to the first \(m\)
coordinates and write
\[
       \Theta_z=(W_0(z)^*W_0(z))^{-1/2}.
\]
The row is \(t_z\Theta_z\) on those coordinates, and the active block
of the transition is
\[
                         \Theta_{T_hz}C_{h,z}\Theta_z.
\]
The inactive block is the identity.

For positive \(D,D'\ge a_*^2I\), the integral representation of the
inverse square root and the resolvent identity give
\begin{equation}\label{basis:inverse-square-root}
 \norm{D^{-1/2}-{D'}^{-1/2}}_{\op}
 \le \frac{\norm{D-D'}_{\op}}{2a_*^3}.
\end{equation}
Indeed,
\[
 D^{-1/2}=\frac1\pi\int_0^\infty t^{-1/2}(D+tI)^{-1}\,dt,
 \qquad
 \frac1\pi\int_0^\infty
       \frac{t^{-1/2}}{(t+a_*^2)^2}\,dt=\frac1{2a_*^3}.
\]
The integral identity follows first for positive scalars by the
substitution \(t=a_*^2u\), and then for matrices by diagonalization.

Set
\[
                         \tau_0=\frac{V^{-140}}{100L_0}.
\]
Consider two points outside all the exceptional sets above.
For a transition require the same at both translated points.
If the real and imaginary parts of all the kernel entries used
in the finite formulas differ by at most \(\tau_0\), then the
projection entries in \eqref{basis:needed-entries} differ by at
most \(3V^{-120}\). Hence the arrays \(t,G,C\) differ in their
respective Euclidean or Frobenius norms by at most \(V^{-103}\).
Their ranks agree, since \(V^{-103}<a_*^2\).
We have \(\norm{\Theta_z}_{\op}\le V^{10}\), and
\eqref{basis:inverse-square-root} gives
\(\norm{\Theta_z-\Theta_{z'}}_{\op}\le V^{-73}\).
Changing one factor at a time in \(t\Theta\) and \(\Theta_hC\Theta\),
and using the bounds just obtained, shows that both the row and the
full transition matrix vary by at most \(V^{-40}\) in the required
norm. For the transition, conversion from operator norm to
Frobenius norm costs at most \(\sqrt r\), which is absorbed by
the stated bound.
These estimates also cover rank zero, where the row is zero and
the transition is the identity.

\subsection*{The rectangular partitions}

For a fixed \(h\), all indices needed in the finite formulas belong
to
\[
                 n_\ell,\ k_j,\ k_j+h,\ 0.
\]
At most
\[
                N_{\rm ent}=10(M+2J+1)^2\le V^{605}
\]
real scalar kernel entries at \(z\) or at \(T_hz\) suffice.
Every such complex kernel entry is an average of products of
one-bounded functions of the two separate vertices, by
\eqref{bundle:kernel}. Lemma~\ref{prelim:rankone-step} therefore
approximates it to \(L^2\) error \(d_1\) with
\(\log L\le Cd_1^{-2}\log(C/d_1)\).
Choose
\[
                         d_1=\frac{\tau_0}{10\sqrt{N_{\rm ent}}\,V^2}.
\]
Refine the partitions over all \(N_{\rm ent}\) entries.
By Chebyshev and a union bound, the proportion of points at which
any entry has error greater than \(\tau_0/4\) is at most
\[
                   16N_{\rm ent}d_1^2/\tau_0^2\le V^{-4}.
\]
Two remaining points in the same cell have all required kernel
entries within \(\tau_0\).
Including the exceptional sets for the basis and projection at
both \(z\) and \(T_hz\), the total exceptional measure is at most
\[
           2(V^{-3}+V^{-12}+V^{-20})+V^{-4}\le5V^{-3}.
\]

On a cell containing a nonexceptional point, take the actual row
or transition matrix at one such point as the approximating value.
On any other cell use the zero row or the identity matrix.
This preserves the row bound and unitarity.
The error is at most \(V^{-40}\) at nonexceptional points; elsewhere
it is at most \(2\lambda^{-1}\) for the row and \(2\sqrt r\) for a
unitary matrix. Consequently either squared \(L^2\) error is at most
\[
                   V^{-80}+20\max(\lambda^{-2},r)V^{-3}
                                \le\zeta^2.
\]
For the row, use only the entries at \(z\), so that its partitions
are independent of \(h\). For each transition the same estimates
hold separately, with partitions allowed to depend on \(h\).

Finally, \(J\le V^{11}\), \(L_0\le V^{20}\), \(M\le V^{301}\),
\(\tau_0^{-1}\le V^{162}\), and \(d_1^{-1}\le V^{470}\).
Thus the logarithm of the total number of classes is bounded by
\[
                CN_{\rm ent}d_1^{-2}\log(C/d_1)\le V^{2000}.
\]
Since \(V\) is polynomial in \(\delta^{-1},\zeta^{-1}\), this is the
claimed bound \eqref{bundle:step-errors}.
\end{proof}

\section{Two elementary matrix inequalities}\label{matrix:section}

The arguments below use the ordinary, unnormalized Frobenius norm
\(\norm{M}_{\HS}^2=\Tr(M^*M)\), and the trace norm
\(\norm{M}_1\), the sum of the singular values of \(M\).
The following estimate will allow us to transfer an approximate symmetry
of row inner products to an approximate symmetry of the rows themselves.
We include the underlying square-root inequality.

\begin{lemma}[Square roots of positive matrices]\label{matrix:square-root}
If \(M,N\) are positive semidefinite matrices of the same size, then
\[
                 \norm{M^{1/2}-N^{1/2}}_{\HS}^2
                         \le \norm{M-N}_1.
\]
\end{lemma}

\begin{proof}
Put \(A=M^{1/2}\), \(B=N^{1/2}\), and \(S=A-B\).
In an orthonormal eigenbasis of \(S\), with eigenvalues \(s_j\), positivity
of \(A,B\) gives
\[
       (A+B)_{jj}\ge |A_{jj}-B_{jj}|=|s_j|.
\]
Consequently
\[
 \Tr(S^2)\le \Tr\bigl(|S|(A+B)\bigr).
\]
The identity \(M-N=AS+SB\), together with cyclicity of trace, gives
\[
 \Tr\bigl(|S|(A+B)\bigr)
       =\Tr\bigl(\operatorname{sign}(S)(M-N)\bigr)
       \le \norm{M-N}_1.
\]
For the last inequality, diagonalize \(M-N\) and use that every diagonal
entry of the Hermitian contraction \(\operatorname{sign}(S)\) lies in
\([-1,1]\). Since \(\Tr(S^2)=\norm{A-B}_{\HS}^2\), this proves the claim.
\end{proof}

\begin{lemma}[Transferring a symmetry to a factor]\label{matrix:purification}
Let \(Z\) be an \(m\)-by-\(r\) complex matrix, let \(\rho=ZZ^*\), and let
\(U\) be an \(m\)-by-\(m\) unitary matrix. Then some \(r\)-by-\(r\)
unitary matrix \(D\) satisfies
\[
       \norm{UZ-ZD}_{\HS}^2
                   \le \norm{U\rho U^*-\rho}_1.
\]
\end{lemma}

\begin{proof}
Expanding the square and maximizing the resulting trace pairing over
unitary \(D\) gives
\begin{equation}\label{matrix:minimum}
 \min_D\norm{UZ-ZD}_{\HS}^2
             =2\Tr\rho-2\norm{Z^*UZ}_1.
\end{equation}
Indeed, for any square matrix \(A\), singular-value decomposition shows
\(\max_{D\ {\rm unitary}}\operatorname{Re}\Tr(AD)=\norm{A}_1\).

Write \(Z=\rho^{1/2}V\) in polar form. The restriction of the partial
isometry \(V\) is an isometry from \((\ker Z)^\perp\) onto
\(\Ran\rho\). The matrix \(\rho^{1/2}U\rho^{1/2}\) is supported on
\(\Ran\rho\) on both sides. Thus multiplication by \(V^*\) and \(V\)
preserves its nonzero singular values, and
\[
             \norm{Z^*UZ}_1=\norm{\rho^{1/2}U\rho^{1/2}}_1.
\]
Set \(\rho'=U\rho U^*\). Since
\((\rho')^{1/2}=U\rho^{1/2}U^*\), right multiplication by \(U^*\)
shows that the last trace norm is
\(\norm{\rho^{1/2}(\rho')^{1/2}}_1\). It is at least the real part of
the trace of that product. Since \(\Tr\rho'=\Tr\rho\), equation
\eqref{matrix:minimum} is therefore at most
\[
 \Tr\rho+\Tr\rho'-2\operatorname{Re}\Tr\bigl(\rho^{1/2}(\rho')^{1/2}\bigr)
       =\norm{\rho^{1/2}-(\rho')^{1/2}}_{\HS}^2.
\]
Apply Lemma~\ref{matrix:square-root}.
\end{proof}

When \(Z\) is obtained by putting one index of a tensor into its columns,
right multiplication by \(D\) acts on that tensor index as \(D^{\mathsf T}\).
The transpose is again unitary. Thus Lemma~\ref{matrix:purification}
can be used directly to obtain an action on an omitted tensor index.

\end{document}